\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[colorlinks=true,allcolors=blue!55!black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Ord}{\operatorname{Ord}}
\newcommand{\D}{\mathcal D}

\title{Exact Isometries and Arithmetic Universality in Shortest Tensor Decompositions}
\author{Jonathan M. Alter}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For one fixed integer three-way tensor of known rank, deciding whether two shortest integral decompositions belong to the same exact replacement-isometry orbit is $\Sigma^1_1$-complete, even when the two lists share a prescribed set of summands. The metric has exactly three positive distances. Its isometries are precisely the symmetries of the unweighted nonempty-intersection graph, and each lifts to a permutation of actual rank-one products preserving all shortest lists. The graph interprets arithmetic without parameters and its stabilizers have universal group retracts of the indicated countable-graph type. The same tensor has a common decidable, vertex-transitive normalized comparison over infinite local rings, with robustness to simultaneous distance-reading errors. The construction uses an integral scheme realization of arbitrary affine polynomial systems and explicit unimodular certificates.
\end{abstract}

\paragraph{AI disclosure.}
Jonathan Alter directed the research program. ChatGPT generated the mathematical construction, arguments and manuscript; the arguments were reviewed using independent AI proof passes. No independent human mathematical verification or end-to-end formal verification is claimed.


\section{Introduction and realization problem}

\subsection*{Main results}
Let \(\mathcal X=\mathcal D_r(T;\mathbb Z)\) be the unordered shortest integral product lists of a fixed integer three-way tensor \(T\) of known rank \(r\). Distinct terms of a shortest list cannot coincide, so they may be regarded as a finite set of rank-one arrays. The replacement metric is \(d(X,Y)=r-|X\cap Y|\). Let \(\Delta\) join distinct lists with nonempty intersection, and let \(\mathcal P\) be the set of all products appearing in the lists.

\paragraph{Exact incidence realization (Theorem~\ref{thm:exact-intersection}).}
Given any nonempty computably enumerable bipartite graph \(B\) on two copies of \(\mathbb N\), ignoring isolates, a tensor can be constructed whose entire shortest integral decomposition space is indexed by \((e,k)\in E(B)\times\mathbb N\). Each vertex owns a disjoint family of 242 summands, each list has its two endpoint families and \(r-484>0\) private summands, and for distinct lists over edges \(e,f\),
\[
\boxed{|X\cap Y|=242\,|e\cap f|.}
\]
The three possible positive distances are \(r-484,r-242,r\); all three occur in the fixed instance below. The unordered scheme also retains the smooth projection, rational geometric fibers and real analytic trivialization of Theorem~\ref{thm:fixed}.

\paragraph{Exact symmetry (Theorem~\ref{thm:exact-symmetries}).}
If all active vertices of \(B\) have degree at least two, then
\[
\operatorname{Isom}(\mathcal X,d)=\operatorname{Aut}(\Delta).
\]
Writing \(\operatorname{Aut}(\mathcal P,\mathcal X)\) for permutations of actual summands preserving the family of shortest lists, the maps
\[
\operatorname{Aut}(\mathcal P,\mathcal X)\longrightarrow
\operatorname{Isom}(\mathcal X,d)\longrightarrow\operatorname{Aut}(B)
\]
are continuous split surjections in the pointwise convergence topologies. The kernels are respectively the product of symmetric groups of degree 242 per vertex and degree $r-484$ per list, and the product of countably infinite symmetric groups per edge.

\paragraph{One fixed tensor (Theorems~\ref{thm:exact-orbits} and \ref{thm:same-tensor}).}
For one fixed integer tensor of known rank, each orbit question between two supplied shortest integral lists---under exact replacement isometries, unweighted intersection-graph automorphisms, or permutations of the actual products preserving the list family---is \(\Sigma^1_1\)-complete under computable many-one reductions. That hardness holds even when the lists share a prescribed set of actual summands. The integral graph has diameter three, interprets standard arithmetic without parameters, and its point stabilizers admit the topological retracts described in Theorem~\ref{thm:groups}.

Moreover, one tensor exhibits all these integral conclusions with multiplicity \(2K\) in place of 242 and, simultaneously, a common decidable and vertex-transitive normalized graph over every infinite local ring. For every cutoff fraction in \([3/5,4/5]\), the integral graph is unchanged; the finite nonzero local-ring graphs have diameter two and quantifier-rank stabilization at ring size at least \(2k\) for depth \(k\). At cutoff \(2/3\) the normalized comparison is invariant under simultaneous eight-percent multiplicative errors in the distance readings. Exact metric symmetry is asserted over the integers; local simplicity concerns the normalized graph, not its literal intersections or exact isometries.

Section 20 also identifies cross-tensor intersection-graph isomorphism with uncolored bipartite graph isomorphism in this incidence class. These are questions about abstract permutations of complete minimal decompositions, not ambient linear tensor isomorphism. Ganz's one-entry integral tensor-rank construction~\cite{ganz5} and the established analytic complexity of computable graph isomorphism~\cite{calvert,HKSS} are important precedents; our focus is the exact realization in the actual shortest-list metric and its induced incidence action.

Sections 1--8 establish the scheme realization; Sections 9--18 develop the arithmetic and comparison machinery. Sections 19--21 prove the exact symmetry and simultaneous local comparison. Control of every shortest list is the algebraic prerequisite for these identifications.

\subsection*{Algebraic foundation}
Let \(K\supseteq\Q\) be a field. For an ordinary three-way tensor \(T\), write \(\D_r(T;K)\) for unordered lists of \(r\) nonzero rank-one arrays summing to \(T\). Arrays, rather than triples of vectors, remove precisely the two independent rescalings of each triple. The ambient stabilizer of \(T\) is not quotiented out. The ordered decomposition scheme \(\Ord_r(T)\) is the sum fiber inside the product of \(r\) copies of the affine Segre cone minus its origin, with its usual scheme structure defined by the two-by-two flattening minors.

Schaefer and \v{S}tefankovi\v{c}~\cite[Sections 2.3 and 3.3]{SS} discuss the difficulty of obtaining universality of unrestricted tensor realization spaces. Their universality result (Corollary 3.7) controls a restricted realization model. Here the summands are unrestricted and the entire fiber is identified after passing to arrays and forgetting order. The precise quotient matters: their discussion concerns ordered factor triples. The present result is not an assertion about that unquotiented space.

\begin{theorem}\label{thm:main}
Let \(X\) be any affine finite-type \(\Q\)-scheme presented by rational polynomial equations. Given a division-free arithmetic circuit presentation of the equations, one can construct in deterministic polynomial bit time a rational three-way tensor \(T\) and an integer \(r\) such that:
\begin{enumerate}
\item For every field \(K\supseteq\Q\), \(\rank_K T\ge r\), and there is an explicit polynomial encoding and permutation-invariant polynomial inverse giving
\[
X(K)\longleftrightarrow\D_r(T;K).
\]
In particular, \(\rank_K T=r\) if and only if \(X(K)\ne\varnothing\).
\item As \(\Q\)-schemes, \(\Ord_r(T)\cong\coprod_{\sigma\in S_r}X\), equivariantly for the action of \(S_r\) on the labels by permutation. Its permutation quotient is isomorphic to \(X\), with no reducedness assumption. These isomorphisms are preserved under arbitrary \(\Q\)-base change.
\item Over \(\R\) and \(\C\), the unordered point correspondence is a semialgebraic homeomorphism, compatible with conjugation.
\end{enumerate}
\end{theorem}
Input size includes variables (also unused ones), gates, wires, output indices, and binary lengths of rational constants. The polynomial-time guarantee concerns the dense tensor and length, not expansion of the encoding into monomials or evaluation at a solution. The rank claim is a lower bound in fields with no solution. The ordinary rank, not border rank or symmetric rank, is used throughout.

\section{A separated rank-one matrix section}
Write \(uv^\top\) for an outer product, including over \(\C\).
\begin{lemma}\label{lem:matrix}
There is a rational affine matrix space \(A+L\) whose rank-at-most-one scheme is isomorphic to \(X\). It has a fixed five-by-five block of ones, indexed by rows \(I\) and columns \(J\). The rational space \(L\) has a basis \(B_i=u_iv_i^\top\) with pairwise distinct left lines and pairwise distinct right lines; each \(u_i|_I\) and \(v_i|_J\) has at most two nonzero coordinates.
\end{lemma}
\begin{proof}
Introduce a distinct variable for every circuit gate, including constants, retaining the original variables. Gate constraints are linear equations and products \(z=uv\), with specified outputs zero. Each solution has a unique extension to gate values, over any commutative \(\Q\)-algebra.

Fix \(M_{00}=1\). All rank-one minors then give \(M_{ij}=M_{i0}M_{0j}\); thus write \(M=xy^\top\) with \(x_0=y_0=1\), also over rings. Put variables in row zero, and add a fresh copy \(v'\) of the second input of each product, imposing all linear and copy constraints in row zero. Add a separate column \(c\) with \(M_{0c}=1\). For each product use fresh rows \(i,a,b\) and impose
\[
 M_{ac}=M_{bc}=1,\qquad M_{i0}=M_{a,u},\qquad M_{i,v'}=M_{b,z}.
\]
The subscripts \(u,z\) are original variable columns. These equations force \(x_a=x_b=1, x_i=u, uv=z\), exactly, so all auxiliary factors are determined by the source coordinates. If the affine linear constraints themselves are inconsistent, the source scheme is empty; substitute the equivalent empty system \(s^2=0,s^2=1\) with separate output variables fixed to the specified constants, whose matrix constraints are linearly consistent.

The old direction space has a rank-one spanning list: a basis for the row-zero homogeneous kernel, all free coordinate matrices, and the paired directions of the remaining entry equalities. Fresh rows and the duplicate column ensure both cross entries of each equality rectangle are free. For a paired equality between \((i,j)\) and \((k,\ell)\),
\[
 E_{ij}+E_{k\ell}=(e_i+e_k)(e_j+e_\ell)^\top-E_{i\ell}-E_{kj}.
\]
All three rank-one matrices on the right satisfy the homogeneous constraints.

Adjoin five rows \(I\) and five columns \(J\); fix their mutual block to ones and fix \(M_{p0}=M_{0q}=1\) for one chosen pair \(p\in I,q\in J\). Adjoin two padding rows \(U\) and two padding columns \(V\), setting \(M_{U,J}=M_{I,V}=0\). Leave all other new entries free. In the rank-one chart the single connecting pair and the ones block force all anchor factors to one, and the padding factors to zero. Thus the scheme correspondence is unchanged. Add zero dummy factors in row or column zero if necessary, to make each old side at least three-dimensional before the enlargement.

Here is an explicit separated basis construction. Let \(H,B\) be the old row and column spaces. For every old rank-one generator \(uv^\top\), use the rectangle
\[
 (\langle u\rangle+U)\otimes(\langle v\rangle+V).
\]
Together with \(U\otimes(B+V)\) and \((H+U)\otimes V\), these span the allowed variations outside anchor rows and columns. For \(I\times B\), use \((I\setminus\{p\})\times B\) and \(I\times(B\setminus\{0\})\); use the transposed prescription for \(H\times J\), with the forbidden entry \((0,q)\). These rectangles span precisely the remaining allowed variations. Here subsets of coordinate indices denote their coordinate spans.

Subdivide each rectangle into the two-by-two subspaces formed by pairs of basis vectors on each side, in particular using coordinate pairs on anchor sides. In such a subspace take products
\[
 (l_1+t l_2)(h_1+t^2h_2)^\top
\]
for four distinct positive integers \(t\), avoiding every previously used left and right line. Each previous line forbids at most one positive integer per side; the four selected products span their subspace by the Vandermonde determinant for powers \(0,1,2,3\). Retain an independent spanning sublist of the resulting list. All anchor supports are at most two, and the left and right lines are separated. There are polynomially many rectangles, pairs and trials, and all rational entries and linear solves have polynomial bit size by determinant bounds. Choose \(A\) by rational linear elimination. The rank-one section, with its polynomial encoding and inverse over rings, is exactly the source scheme.
\end{proof}

\section{The tensor and its exact rank}
Let \(m=\dim L\). Enlarge the common row and column spaces by private bases \(a_1,\ldots,a_m\) and \(b_1,\ldots,b_m\), respectively. Take an independent third-mode basis \(g,e_1,\ldots,e_m\) and put \(f_i=e_i+g\). Define
\begin{equation}\label{eq:tensor}
 T=A\otimes g+\sum_{i=1}^{m}\bigl(a_i\otimes v_i\otimes e_i+u_i\otimes b_i\otimes f_i\bigr),\qquad r=2m+1.
\end{equation}
For any rank-one \(P=A-\sum_i t_iB_i\), the canonical list is
\begin{equation}\label{eq:canonical}
 P\otimes g,\qquad (a_i-t_i u_i)\otimes v_i\otimes e_i,\qquad
 u_i\otimes(b_i+t_i v_i)\otimes f_i\quad (1\le i\le m).
\end{equation}
The list consists of nonzero rank-one terms and sums to \(T\), since the changes to the two mixed blocks sum to \(\sum_i t_iB_i\otimes g\).

\begin{lemma}\label{lem:rank}
Over every extension field of \(\Q\), every decomposition has at least \(2m+1\) terms. At equality, two successive pivot projections leave \(P\otimes g\) with rank-one \(P\in A+L\).
\end{lemma}
\begin{proof}
The private-row parts of the summands span the private row space, since the corresponding slices \(v_i\otimes e_i\) are independent. Choose \(m\) summands with independent private row components. Project onto the common rows along their full row factors, sending \(a_i\mapsto w_i\). This kills the chosen group. The private column slices of the image remain \(u_i\otimes f_i\), independent. Among surviving summands choose \(m\) with independent private column components and project onto common columns along their full column factors, sending \(b_i\mapsto z_i\). The residual is
\begin{equation}\label{eq:residual}
 R=\left(A+\sum_i u_i z_i^\top\right)\otimes g
   +\sum_i(w_i v_i^\top+u_i z_i^\top)\otimes e_i.
\end{equation}
If all \(e_i\) coefficients vanish then \(w_i=t_i u_i,z_i=-t_i v_i\) for scalars \(t_i\), by comparing outer products, including the zero case. The \(g\) coefficient has the fixed block of ones, so \(R\ne0\) in every case. At least one term survives both projections, proving the lower bound.

At equality the residual is a single rank-one term \(xy^\top\otimes(cg+\sum_i d_i e_i)\). Put \(E=\{i:d_i\ne0\}\). For \(i\in E\),
\[
 w_i v_i^\top+u_i z_i^\top=d_i xy^\top.
\]
Projecting the rows modulo \(\langle u_i\rangle\) and columns modulo \(\langle v_i\rangle\) implies \(x\parallel u_i\) or \(y\parallel v_i\). Pairwise separation implies \(|E|\le2\). For indices outside \(E\), the scalar substitutions above hold.

Choose a row of \(I\) missed by all exceptional \(u_i\), possible because \(2|E|\le4\). Restricting the \(g\) coefficient equation to that row and \(J\) gives \(cx_p y_J^\top=(1,1,1,1,1)\). Thus \(c\ne0\) and \(y\) is parallel to no \(v_i\). Subtract the sum of \(e_i\) coefficients from the \(g\) coefficient in \eqref{eq:residual}:
\[
 (c-\sum_i d_i)xy^\top=A-\sum_i w_i v_i^\top.
\]
Choose a column of \(J\) missed by the exceptional \(v_i\). Its restriction to \(I\) is all ones; consequently \(x\) is parallel to no \(u_i\). Hence \(E=\varnothing\). Absorbing \(c\) into a factor yields \(R=P\otimes g\), with \(P=A-\sum_i t_iB_i\).
\end{proof}

\section{Recovery of the whole fiber over fields}
Use the two pivot groups of Lemma~\ref{lem:rank} for an arbitrary length-\(r\) decomposition. In the changed private bases \(a_i'=a_i-t_i u_i\), \(b_i'=b_i+t_i v_i\), the two projection kernels are the private subspaces. The first group has pure private row factors, the second pure private column factors; the second group's column factors were unchanged by the first projection. Formula \eqref{eq:canonical} expresses \(T\) in these coordinates. Write \(P=xy^\top\). The surviving term is \((x+\alpha)\otimes(y+\beta)\otimes g\), with private \(\alpha,\beta\), after rescaling.

The first group of \(m\) terms alone must supply the private-row/common-column block
\[
 \sum_i a_i'\otimes v_i\otimes e_i-\alpha\otimes y\otimes g.
\]
If \(\alpha\ne0\), its third unfolding has rank \(m+1\): in any nonzero row of \(\alpha\), membership of \(\alpha y^\top\) in the span of \(a_i'v_i^\top\) would force \(y\parallel v_i\), impossible by the anchor block. Thus \(\alpha=0\). Similarly \(\beta=0\), using the basis \(g,f_1,\ldots,f_m\) and \(x_I\).

The first projected group now decomposes \(\sum_i a_i'\otimes v_i\otimes e_i\). Its matrix factors form a basis of the third unfolding image, whose only rank-one lines are the individual \(a_i'v_i^\top\): two nonzero rows would be nonproportional. Comparing coefficients forces each third factor. The same argument applies to the second group. Full summands therefore have the form
\[
 a_i'\otimes(v_i+\gamma_i)\otimes e_i,\qquad
 (u_i+\delta_i)\otimes b_i'\otimes f_i,
\]
where the corrections are private. The \((i,j)\) private-private slice gives \((\gamma_i)_j e_i+(\delta_j)_i f_j=0\). As \(e_i,f_j\) are independent, both corrections vanish. This proves uniqueness of the unordered list above \(P\).

For a symmetric inverse, let \(\ell_0\) read a fixed \((I,J,g)\) entry in original coordinates. It is one on the common term and zero on each mixed term of \eqref{eq:canonical}, since \(B_i|_{I\times J}=0\). Then
\begin{equation}\label{eq:decoder}
 \sum_{S\text{ in list}}\ell_0(S)S=P\otimes g.
\end{equation}
Read input labels from row zero, while the \(t_i\) are linear coordinates of \(A-P\) in the fixed rational basis. Both maps are polynomial; continuity and conjugation compatibility follow. This proves the field-point statements of Theorem~\ref{thm:main}.

\section{Scheme-theoretic recovery}
We now prove the assertion with nilpotents included. All statements are over \(\Q\); residue fields therefore contain \(\Q\). The canonical ordered list \eqref{eq:canonical} is a morphism from \(X\) to \(\Ord_r(T)\). A fixed rational nonzero entry in every term ensures it is nowhere zero. The affine sum fiber defined by the rank-at-most-one minors in fact has no zero-term point: this follows over each residue field by the rank lower bound. Thus working with cones punctured at the origin does not discard any scheme point.

\subsection{Canonical order charts}
In addition to \(\ell_0\), let \(\ell_i^A\) read private row \(a_i\), a common column with nonzero coordinate of \(v_i\), and third coordinate \(e_i\), divided by that nonzero rational coordinate. Let \(\ell_i^B\) read a common row with nonzero coordinate of \(u_i\), private column \(b_i\), and third coordinate \(e_i\), divided by the coordinate of \(u_i\). On canonical lists all these markers are one on exactly their own type and zero on all other types, identically over the source ring.

In the ordered scheme define \(U_\sigma\) by inverting the product of the \(r\) markers assigned to their respective ordered slots by permutation \(\sigma\). Every scheme point has one canonical type assignment in its residue field by the field proof. Thus these opens cover and are pairwise disjoint. A finite disjoint open cover is clopen. It remains to prove exact equality of the universal lists and canonical lists on these charts, not just on their residue fields.

\subsection{Elimination in local rings}
Fix a scheme point of \(U_\sigma\) and write \(R\) for its local ring. Every summand has an entry that is a unit in \(R\). The flattening minors give exact factors on such a chart: if \(S_{i_0j_0k_0}=c\) is a unit, set
\[
 x_i=S_{ij_0k_0}/c,\quad y_j=S_{i_0jk_0}/c,\quad z_k=S_{i_0j_0k}.
\]
The minors give \(S_{ijk}=x_i y_j z_k\) identically. Indeed the first unfolding minors imply \(S_{ijk}c=S_{ij_0k_0}S_{i_0jk}\), and the second imply \(S_{i_0jk}c=S_{i_0jk_0}S_{i_0j_0k}\). No reducedness hypothesis is used.

Select the \(m\) A-type summands from the prescribed order. In residue their private row factors are nonzero multiples of the respective private basis coordinates. Their private-row determinant is therefore a unit in \(R\), so their full row factors span a free direct summand complementary to the common rows. Project as before, sending \(a_i\mapsto w_i\). Select the B-type summands; their private-column determinant is again a unit, unaffected by the row projection. The second projection sends \(b_i\mapsto z_i\). Equation \eqref{eq:residual} is now exact over \(R\); the remaining term factors as \(xy^\top\otimes(cg+\sum_i d_i e_i)\). In residue the residual is \(P\otimes g\), with its fixed ones block. Hence \(c\), every \(x_p\) for \(p\in I\), and every \(y_q\) for \(q\in J\) are units.

For each \(i\), choose \(p_i\in I,q_i\in J\) with \((u_i)_{p_i}=(v_i)_{q_i}=0\). On this entry of the \(e_i\) coefficient, \(d_i x_{p_i}y_{q_i}=0\), and unit cancellation gives \(d_i=0\) exactly in \(R\). Comparing one nonzero rational coordinate of \(v_i\) and then one of \(u_i\) yields \(w_i=t_i u_i,z_i=-t_i v_i\). Thus \(P=A-\sum_i t_iB_i=cxy^\top\) has its fixed anchor block and satisfies all rank-one minors over \(R\). Lemma~\ref{lem:matrix} gives an exact source point over \(R\). Absorb \(c\) into a factor, and change private bases as before.

\subsection{Exact recovery of the summands}
The surviving term in the new coordinates is \((x+\alpha)\otimes(y+\beta)\otimes g\). In the private-row/common-column block the \(m\) first-group summands supply \(\sum_i a_i'\otimes v_i\otimes e_i-\alpha\otimes y\otimes g\). Write their projected matrix factors as \(Q_j\) and third factors as \(z_j\). In residue the matrix of \(e_i\) coefficients of \(z_j\) is invertible, by the field identification and the prescribed type labels. Its determinant is a unit in \(R\). Comparing those coefficients and inverting their matrix shows each \(Q_j\) lies exactly in the free span of \(a_i'v_i^\top\). Consequently \(-\alpha y^\top\) is also in that span. In row \(i\), write \(-\alpha_i y^\top=k_i v_i^\top\); evaluating at a missing anchor coordinate of \(v_i\) where \(y\) has a unit yields \(\alpha_i=0\), hence \(k_i=0\). So \(\alpha=0\). The second group proves \(\beta=0\) by the same argument with \(g,f_i\), using missing anchor coordinates of \(u_i\) and unit coordinates of \(x\).

Now consider a projected matrix \(Q_j=\sum_l k_l a_l'v_l^\top\) of A-type \(i\). The coefficient \(k_i\) is a unit by its residue. For \(l\ne i\), distinct rational lines \(v_i,v_l\) have a nonzero rational two-by-two coordinate minor \(\Delta\), a unit in \(R\). A rank-one minor of \(Q_j\) on rows \(i,l\) gives \(k_i k_l\Delta=0\), so \(k_l=0\) exactly. Because the relevant row and common-column coordinates are units, the original pure private row factor and common column factor can now be rescaled to the respective canonical lines. Coefficient comparison in the free span forces the third factor. The same argument applies to B-type matrices. Thus the full terms again have the two forms with private corrections \(\gamma_i,\delta_j\). In the private-private block their equations are \((\gamma_i)_j e_i+(\delta_j)_i f_j=0\), and the two vectors remain independent over \(R\) (use the \(g\) and \(e_i\) coordinates). Both corrections vanish. Every universal summand is exactly canonical over the local ring.

\subsection{Globalization}
The polynomial \eqref{eq:decoder}, interpreted on the ordered scheme, equals \(P\otimes g\) in every local ring. Hence the recovered entries satisfy the affine matrix-chart equations and minors globally, since a section zero in every stalk is zero. Reading source coordinates defines a morphism \(D:\Ord_r(T)\to X\). On each clopen \(U_\sigma\), the local proof gives exact equality of the universal arrays and the permuted canonical encoding of \(D\) in all stalks, thus as morphisms. Conversely the marker identities show \(D\) composed with each canonical encoding is the identity on \(X\). Each \(U_\sigma\) is isomorphic to \(X\), and the permutation action permutes these components regularly. The coordinate ring is the finite product of \(r!\) copies of \(\Q[X]\), with invariant subring the diagonal \(\Q[X]\). This proves the quotient and arbitrary base-change assertion of Theorem~\ref{thm:main}. Over a disconnected base the permutation is allowed to vary locally on clopen components.

\section{Universality over a parameter space}
Let \(S=\mathbb A^b_{\Q}\) with coordinates \(s\), and let \(Z\subseteq\mathbb A^n_{\Q}\times S\) be defined by rational polynomial equations \(h_j(x,s)=0\), retaining the given ideal.

\begin{theorem}\label{thm:family}
In deterministic polynomial bit time one can construct a length \(r\), a rational tensor \(T_0\), fixed nonzero rational vectors \(u,g\), and an injective rational linear map \(B\) such that
\[
 T(s)=T_0+u\otimes B(s)\otimes g,\qquad
 \Ord_r(T(\cdot))\cong Z\times S_r
\]
over \(S\), where \(S_r\) denotes the constant permutation group scheme. The isomorphism is equivariant for the regular permutation action and its quotient is \(Z\), compatibly with arbitrary base change over \(S\). Every field fiber has rank at least \(r\), with equality precisely when that fiber of \(Z\) has a point over the field.
\end{theorem}
\begin{proof}
In the matrix-section construction of Lemma~\ref{lem:matrix}, introduce fresh input columns for all parameters and prescribe their row-zero entries to be \(s_j\). Before imposing each output equation, introduce a fresh final product of the output by a constant one and fix the fresh output variable to zero. This ensures the row-zero linear constraints are consistent for every \(s\): assign inputs, process gates in order, arbitrarily assign product values, and assign those final product values to zero. Linear operations and copy gates then determine their remaining values; no multiplication constraint is imposed until rank one is required.

All parameter dependence of a particular affine solution \(A(s)\) can therefore be confined to row zero. Solve the constant and linear parts by rational elimination; the designated parameter columns make the resulting linear map injective. The old direction space is constant. The separated-basis construction is unchanged, and the five-by-five block remains ones. Formula \eqref{eq:tensor} then gives the stated family, with \(u\) the row-zero coordinate vector. In every field fiber the proofs of Lemma~\ref{lem:rank} and field recovery apply verbatim. Over any commutative \(\Q\)-algebra the anchored matrix chart still represents the source equations with arbitrary specified parameters. In the universal ordered scheme the parameter values belong to each local ring, so the local-ring proof and the global marker argument apply without change, replacing \(A\) by \(A(s)\). They identify every clopen order chart with \(Z\) over \(S\), and give the invariant quotient. Polynomial bit complexity follows by the same determinant bounds.
\end{proof}

In particular any polynomial map \(F:\mathbb A^n\to\mathbb A^b\) is recovered from this sum map on shortest unordered lists over the designated tensor slice, by applying Theorem~\ref{thm:family} to the graph \(F(x)-s=0\). Any morphism between affine finite-type \(\Q\)-schemes is obtained by restricting the base to a closed affine subscheme and presenting its graph. Every nonzero difference of tensors in the slice has rank one. At each fiber the completed local rings, tangent spaces and truncated power-series solutions are preserved after fixing an ordering. For example, a geometrically unique unordered decomposition can have any specified finite local \(\Q\)-algebra with residue field \(\Q\) as its coordinate ring: present the algebra by generators and relations and take the base to be a point.

\section{Exact local recovery exponents}
Apply Theorem~\ref{thm:family} to a graph \(F(x)=s\). Work over \(\R\) or \(\C\) with Euclidean norms and the product Frobenius norm on ordered lists. Fix \(F(x_0)=s_0\) and the corresponding ordered list \(y_0\). Let \(E(x)\) denote the polynomial continuation of that list at parameter \(F(x)\), and \(D\) the symmetric polynomial decoder reading the source input coordinates, without reference to \(s\). Write \(X_0=F^{-1}(s_0)\) and \(Y_0=\Ord_r(T(s_0))(K)\) for \(K=\R\) or \(\C\).

\begin{theorem}\label{thm:exponent}
For every \(0<\theta\le1\), the following local estimates are equivalent, with instance-dependent constants:
\begin{align*}
 \operatorname{dist}(x,X_0)&\le C\|F(x)-s_0\|^\theta &&(x\text{ near }x_0),\\
 \operatorname{dist}(y,Y_0)&\le C'\left\|\sum_i y_i-T(s_0)\right\|^\theta &&(y\text{ near }y_0).
\end{align*}
The second estimate concerns arbitrary nearby lists of rank-one arrays, and holds equally for unordered lists with minimum matching distance.
\end{theorem}
\begin{proof}
Let \(\rho=\|\sum_i y_i-T(s_0)\|\). In the polynomial local ring at \(y_0\), the components of \(F(D(y))-s_0\) and \(y-E(D(y))\) belong to the ideal generated by the summand minors and sum equations. This follows from the exact scheme identification on the relevant clopen order chart, not merely vanishing on its points: both expressions are zero in the local quotient ring. Write each expression as a combination of the ideal generators, clear denominators nonzero at \(y_0\), and bound all coefficients in a neighborhood. On lists of rank-one arrays the minors vanish, giving
\[
 \|F(D(y))-s_0\|+\|y-E(D(y))\|\le C_1\rho .
\]
Apply the source estimate at \(D(y)\), take a closest solution of the source fiber, and use local Lipschitz continuity of the polynomial \(E\). Since \(\rho\le\rho^\theta\) near zero, this proves the list estimate.

Conversely set \(y=E(x)\). Its residual is bounded by a constant times \(\|F(x)-s_0\|\) by affine dependence of \(T\). Apply the list estimate, then decode a closest list using local Lipschitz continuity of \(D\). The closest points exist by closedness (the full rank-at-most-one sum fiber has no zero summand) and remain near their reference points, which are feasible. The finitely many permutations act isometrically and preserve the ordered solution fiber; taking the minimum matching distance gives the unordered assertion.
\end{proof}

\paragraph{Unique decompositions with arbitrarily poor local recovery.}
For \(F(x)=x^d\), \(d\ge2\), the tensor at zero has a unique geometric unordered minimal decomposition, with local algebra \(\Q[x]/(x^d)\). The optimal exponent is exactly \(1/d\), by the scalar inequality \(|x|\le C|x|^{d\theta}\). The supremum of local matching distances of lists with residual at most \(\varepsilon\) is therefore \(\Theta(\varepsilon^{1/d})\): the upper bound is Theorem~\ref{thm:exponent}, and the lower bound uses real \(x\) with \(\|T(x^d)-T(0)\|=\varepsilon\) and the Lipschitz decoder on \(E(x)\). For \(d=2^k\) only \(k\) squarings are needed, hence dimensions are polynomial in \(k\). Constants may depend on the instance. This is local and does not rule out escaping lists far from the reference.

\paragraph{Full symmetric monodromy on one tensor line.}
Take \(F(x)=x^d-x\) over \(\C\), \(d\ge2\). Outside critical values there are exactly \(d\) unordered minimal decompositions. The \(d-1\) roots of \(dx^{d-1}=1\) are simple, with distinct critical values \(-(d-1)x/d\). Local expansion at each critical point has nonzero quadratic coefficient, hence monodromy around that value is a transposition, with the other sheets regular. The polynomial is proper, so defines a covering outside the critical values; its domain is the plane minus a finite set, hence connected. Loops around critical values generate the fundamental group; the transpositions act transitively, and their edge graph is connected, so they generate \(S_d\). The graph isomorphism transfers this monodromy to unordered decomposition lists, not to permutations of terms inside a single list.

\paragraph{A prescribed special fiber on a line.}
For equations \(h(x)=0\), taking \(h(x)=sv\) for any fixed rational vector \(v\) gives that special fiber at \(s=0\) on a tensor line of rank-one direction (even when generic fibers are empty). In the univariate examples above complex fibers are everywhere nonempty and the complex rank is constant throughout the line.
\section{One integral construction in every characteristic}
The preceding rational construction uses separated lines. We replace that basis selection by an integral construction with separation after reduction modulo every prime, including two. Throughout this section the circuits use integer constants, addition, subtraction and multiplication.

\begin{theorem}\label{thm:integral}
Let \(S=\mathbb A^b_{\mathbb Z}\) and let \(Z\subseteq\mathbb A^n_S\) be specified by integer circuit equations. In deterministic polynomial bit time one constructs an integral tensor family
\[
 T(s)=T_0+u\otimes B(s)\otimes g
\]
with \(u,g\) coordinate vectors and \(B\) a split injection of free integral modules, together with a length \(r\), such that the ordered length-\(r\) scheme defined by summation and all flattening minors satisfies the following equivariant isomorphism over \(S\):
\[\Ord_r(T(\cdot))\cong Z\times S_r.\] The quotient is \(Z\), compatibly with arbitrary base change. Over every field the rank is at least \(r\), with equality precisely on parameters for which the source fiber has a point over that field.
\end{theorem}
Here \(S_r\) is the constant scheme of permutations, not a quotient requiring division by \(r!\). An ordering over a disconnected test ring can vary between clopen components.

\subsection{The integral basis requirement}
We require a basis of the integral matrix direction lattice of rank-one products which remains a basis over every base ring and whose two factor-line lists remain separated in every field. The previous five-coordinate support condition is replaced by the condition that the all-ones vector on the anchor coordinates belongs to the span of no subset of at most two restricted factors, over any field. Indeed the exceptional set in Lemma~\ref{lem:rank} still has size at most two. Apply a row functional annihilating their left anchor restrictions and taking value one on the ones vector to the first anchor equation. Apply the corresponding column functional in the second equation. These give the two constant nonzero restrictions needed to eliminate every exceptional index. This argument uses no infinitude of the field. A binary vector has entries zero or one; distinct nonzero binary vectors are nonproportional over every field by their supports.

\subsection{An integral starting basis}
For \(1\le a\le1023\), let \(v(a)\) be the ten binary digits of \(a\), least significant first. The following are the 100 left codes, read across rows and then down:
\begin{center}
\begin{tabular}{rrrrrrrrrr}
638 & 262 & 760 & 368 & 815 & 708 & 966 & 862 & 758 & 668 \\
945 & 543 & 30 & 861 & 477 & 795 & 1017 & 256 & 665 & 54 \\
923 & 161 & 116 & 381 & 481 & 890 & 253 & 390 & 557 & 105 \\
588 & 1006 & 14 & 749 & 222 & 418 & 287 & 187 & 939 & 889 \\
785 & 399 & 164 & 781 & 817 & 74 & 143 & 633 & 976 & 456 \\
130 & 136 & 2 & 893 & 6 & 215 & 793 & 221 & 170 & 894 \\
171 & 297 & 322 & 204 & 553 & 898 & 695 & 641 & 210 & 986 \\
1018 & 202 & 916 & 393 & 306 & 23 & 370 & 425 & 965 & 150 \\
271 & 67 & 340 & 309 & 838 & 618 & 601 & 4 & 611 & 957 \\
725 & 347 & 68 & 318 & 364 & 839 & 314 & 493 & 714 & 324 \\
\end{tabular}
\end{center}
Their corresponding right codes are:
\begin{center}
\begin{tabular}{rrrrrrrrrr}
190 & 493 & 484 & 722 & 181 & 59 & 263 & 999 & 962 & 24 \\
973 & 768 & 367 & 866 & 414 & 19 & 563 & 807 & 429 & 375 \\
386 & 593 & 862 & 10 & 464 & 48 & 725 & 186 & 639 & 979 \\
978 & 202 & 122 & 774 & 252 & 952 & 840 & 965 & 474 & 353 \\
525 & 364 & 915 & 538 & 257 & 795 & 985 & 111 & 604 & 767 \\
800 & 817 & 377 & 881 & 303 & 38 & 444 & 94 & 214 & 349 \\
526 & 626 & 372 & 941 & 152 & 964 & 283 & 947 & 720 & 559 \\
95 & 320 & 703 & 325 & 314 & 182 & 818 & 81 & 642 & 153 \\
739 & 706 & 317 & 496 & 166 & 738 & 50 & 83 & 616 & 547 \\
416 & 33 & 244 & 759 & 609 & 984 & 847 & 994 & 467 & $*$ \\
\end{tabular}
\end{center}
The star denotes the vector
\[
w=(9449423007809575035508809,559487085100328459856254,0,\ldots,0)^\top.
\]
The displayed two integers are coprime. No ordinary right code is supported on just the first two positions. Both lists are without repetitions. Thus the factors are primitive over \(\mathbb Z\), distinct as lines after reduction in every field, including the exceptional right vector (which is always kept off anchors).

Form the \(100\)-square matrix with rows the vectorized products in table order, indexed by the lexicographic coordinate pairs (left index first). Its determinant is \(+1\). To reproduce the exact calculation, multiply the successive Gaussian-elimination pivots, swapping for the least row with nonzero current entry and changing the sign for every swap; the final product is one. The accompanying dependency-free Python certificate performs fraction-free exact elimination, checks the coprimality and separation, and verifies the ten enlargement rows below. Thus the products form a unimodular basis of the ten-by-ten matrix lattice.

\subsection{Enlarging rectangular bases}
For a nonzero bit vector \(v\) in dimension \(n\), let \(p\) be its least occupied position. Define the \(n\)-element basis
\[
 C(v)=\{v\}\cup\{v\text{ with bit }j\text{ flipped}:j\ne p\}.
\]
Subtracting its first column from the others produces signed coordinate vectors away from \(p\), hence this basis is unimodular. Any forbidden binary vector eliminates at most \(n+1\) possible centers by Hamming distance. With \(M\) forbidden vectors, if \(2^n-1>(n+1)M\), the first admissible positive integer code is found after at most \((n+1)M+1\) trials. On a side containing \(w\), also forbid the three nonzero binary vectors supported on its first two positions.

To add a column to an \(n\)-row rectangle, pair the members of a fresh left basis \(C(v)\) with the new column vector plus distinct binary tags in the old columns. Modulo the old rectangle these products form a basis of the new column, so extension is unimodular. New right factors are separated by their tags and the new coordinate one. The transpose operation adds a row. Starting at ten, grow squares by adjoining a column then a row, with tags of codes \(0,1,\ldots\) in order. For the small cases the first admissible centers, avoiding previously used binary lines and the three extra right exclusions, are:
\begin{center}
\begin{tabular}{rrrrrr}
$n$ & left & right & $n$ & left & right \\
10 & 1 & 12 & 15 & 86 & 96 \\
11 & 24 & 21 & 16 & 96 & 125 \\
12 & 39 & 39 & 17 & 115 & 128 \\
13 & 44 & 70 & 18 & 147 & 139 \\
14 & 77 & 73 & 19 & 176 & 179 \\
\end{tabular}
\end{center}
For \(n\ge20\) even \(M=10(n+1)^2\) satisfies the requisite strict bound, and it continues to hold by induction. The number and bit length of trials and tags are polynomial in the final side lengths.

\paragraph{An anchor rectangle with one hole.}
Start with an \(N\)-square, \(N\ge20\), with binary left side designated as anchors. Add a last anchor row omitting one specified column. Use a fresh right basis \(C(v)\) on the other \(N-1\) columns, avoiding previous right factors and the binary vectors supported on the original first two coordinates. The same search bound holds at dimension \(N-1\), since \(M\le N^2+3\).

For the \(N-1\) new left factors choose distinct nonzero binary tags of length \(N\), excluding the all-ones tag and every complement of a previous left factor; append one in the new coordinate. There are sufficient tags since at most \(N^2+2\) tags are excluded. Old factors end in zero; new factors end in one. Thus no final anchor factor equals the all-ones vector and no two are complementary. Two distinct nonzero binary vectors neither of which is all ones can span the ones vector only if they are complementary: their supports must cover the coordinates and each has an exclusive position, forcing both coefficients to be one; an overlap would require \(2=1\). This proves the anchor condition in every characteristic. Transpose the entire construction for column anchors.

\subsection{Assembly of the integral matrix section}
Use the circuit construction in Theorem~\ref{thm:family}. The free first-row entries are input variables apart from parameters and product outputs apart from the fresh forced final outputs. Copy, constant and linear gate values are determined in order. This provides an integral particular solution affine in the parameters and an integral kernel basis with identity submatrix on the free positions. Coefficients have polynomial bit length by the linear recurrences. Replace each paired equality direction by its rank-one rectangle as in Lemma~\ref{lem:matrix}, keeping both cross units. The triangular change yields an integral rank-one basis of the old direction lattice, valid after every base change. Let its size be \(m_0\).

Enlarge the old row and column spaces to equal length \(N\ge20\) by dummy factors fixed to zero in row or column zero. Take \(N\) at least the original dimensions and \(m_0\). Additional free entries contribute coordinate units, so the resulting old direction count \(m'_0\) is at most \(N^2\). Call these spaces \(H,B_0\). Use \(N+1\) anchors on either side and \(N\) padding coordinates \(U,V\) per side. Fix anchor and padding entries and a single connecting pair as in Lemma~\ref{lem:matrix}. Apply the one-hole construction to anchor rows against \(B_0\), and the transpose to \(H\) against anchor columns. The omitted entry is the single connecting entry with original normalization coordinate; choose the final anchor position for that entry. The two rectangles have disjoint factor supports on each side.

Begin \(U\times V\) with the \(N\)-square basis. For \(H\times V\), adjoin all \(N\) rows of \(H\) using fresh right bases on \(V\) and left factors equal to the new coordinate plus distinct nonzero tags on \(U\). Reserve the first \(m'_0\) positive tag codes for later, using none of them here. Independently extend the same square across \(U\times B_0\) by adding columns using fresh left bases on \(U\) and the analogous tags on \(V\), with the same reservation. Include the initial square once. Projecting onto the added rectangles and then the initial square proves the basis property. Pure padding lines are fresh by the center rule; mixed factors are distinguished by their old coordinate and tags. There are enough tags since \(2^N-1>N^2+N\).

For the \(i\)-th enlarged old basis product \(uv^\top\), now adjoin
\[
 (u+\tau_i)(v+\eta_i)^\top,
\]
with the reserved tags of code \(i\) on \(U,V\) respectively. Projection onto the old block proves the full direction basis is unimodular in its lattice. Nonzero reserved padding restrictions distinguish these factors from each other and the earlier mixed factors. Their old parts remain nonzero in every characteristic because the old products belong to a split integral basis, so neither factor can vanish over a residue field. The anchor rectangles use no padding; all other factors vanish on anchors. The disjoint support blocks and separation conditions therefore hold over every field.

\subsection{Proof of the integral theorem}
Use formula \eqref{eq:tensor} with the integral basis just constructed. All coefficients are integral. Reading the parameter columns of row zero gives a left inverse of the linear parameter map. The rank and full recovery proof over arbitrary fields uses the anchor functionals described above in place of the missing coordinates; every other argument applies without change.

Over a local ring, each required pivot determinant or separating minor can be chosen nonzero in its residue field and is a unit. In the local residual equations the vectors of the surviving product project to vectors with unit coordinates in the quotients by the two primitive factor lines, by the residue-field transversality. Those quotient lines split locally; projecting on both sides forces each exceptional coefficient exactly to zero by cancellation of units. The same reasoning in the mixed blocks gives the exact private-factor elimination and unique line steps of Section 5. Thus the proof works over mixed-characteristic local rings as well.

For global order markers on the A and B types, choose integral linear functionals taking value one on the respective primitive factors (B\'ezout combinations of coordinates); the common marker remains a single fixed anchor entry. These replace division by nonzero rational coordinates. The integral marker charts are again disjoint and clopen by the residue-field identification. The symmetric decoder and the canonical encoding are integral polynomial maps (the direction basis is unimodular in a split lattice). The local-ring proof gives their inverse identities in every stalk, hence globally. As before the invariant ring is the diagonal in a product of \(r!\) copies, independently of characteristic. All claims are therefore preserved under arbitrary base change. The dimension, trial and bit bounds above prove polynomial construction cost. This establishes Theorem~\ref{thm:integral}.

\paragraph{Arithmetic counts.}
For every nonzero finite local ring and every parameter, the number of ordered array lists is precisely \(r!\) times the number of source solutions. Unordered counts have multiplier one. In particular counts modulo all prime powers and their reduction maps are preserved by one integral tensor family.

\section{Undecidability with a supplied shortest list}
\begin{theorem}\label{thm:undecidable}
There exist fixed integral tensors \(T_0,D\), with \(D\) a coordinate product, and a fixed integer \(r\) such that \(T_0+tD\) has rank \(r\) over the integers and over every field after specialization, for every \(t\in\mathbb Z\). One shortest integral list is given by fixed polynomials in \(t\). It is undecidable, given \(t\), whether a second unordered shortest integral array list exists.
\end{theorem}
\begin{proof}
Take a computably enumerable undecidable subset of the nonnegative integers. The Davis--Putnam--Robinson--Matiyasevich theorem~\cite{DPRM} represents it by existence of nonnegative witnesses of a fixed integral polynomial \(P(t,x)=0\). Replace each witness with a sum of four integer squares by Lagrange's theorem, obtaining \(Q(t,z)=0\). Use the source equations
\[
 b^2=b,\qquad (1-b)z_i=0\;(\text{all }i),\qquad bQ(t,z)=0.
\]
The branch \(b=0,z=0\) exists over every base. Over the integers, the only other possibility is \(b=1\), and that branch exists exactly when \(Q\) has a witness. Apply Theorem~\ref{thm:integral}. The parameter vector is primitive since it has a coordinate one, so a fixed unimodular change in the middle mode sends the direction to a coordinate product while preserving all lists.

The baseline point supplies a polynomial integral product list. No shorter list exists even over the rationals; after any field specialization the baseline again certifies equality. Every shortest integral product list defines a point of the ordered scheme. Its ordering is constant because \(\operatorname{Spec}\mathbb Z\) is connected. Conversely every integral source point yields a list of integral products, including the normalized common matrix term. Thus unordered lists biject to integral source points. Deciding whether a second list exists on this fixed pencil, even just for nonnegative \(t\), would decide the chosen undecidable set.
\end{proof}
This is a statement about integer uniqueness, not real or complex uniqueness. The supplied-point/witness-branch trick is elementary; the new role of Theorem~\ref{thm:integral} is to control every shortest list, excluding unintended ones above the supplied point.
\section{Undecidable integral uniqueness on smooth rational fibers}
The previous example uses two disjoint source branches. We now show that the integral obstruction persists in a smooth family with geometrically integral fibers, trivial real geometry, and simultaneous modular second lists.

\begin{theorem}\label{thm:smooth}
For any computably enumerable set \(W\subseteq\mathbb N\), there is a fixed integer tensor line \(T(t)\) varying in one entry, with constant minimal length \(r\) over the integers and every field and a polynomially supplied shortest integral list, with the following properties.
\begin{enumerate}
\item The unordered scheme is a principal open subset of affine space over the parameter line. It is smooth over that line, with geometrically integral rational fibers of the same positive dimension \(d\) in every characteristic.
\item Its real family is analytically isomorphic over the parameter line to \(\R\times\R^d\). Rational points are dense in each real fiber at rational parameters.
\item For each integer parameter a compatible second list exists modulo all integers \(m>1\), distinct from the supplied list even modulo each prime. There are infinitely many lists over every \(p\)-adic integer ring.
\item For \(t\in\mathbb N\), there is just one shortest unordered integral list if \(t\notin W\), and infinitely many if \(t\in W\).
\end{enumerate}
\end{theorem}
\begin{proof}
As in Theorem~\ref{thm:undecidable}, write \(t\in W\) as \(\exists z\in\mathbb Z^k: Q(t,z)=0\). In coordinates \(x=(b,z,h,a,c)\), define
\begin{align*}
 H(t,x)&=(b^2-b)^2+(1-b)^2\left(\sum_i z_i^2+h^2\right)+b^2Q(t,z)^2,\\
 G(t,x)&=1+2H(t,x)+2a^2+3c^2.
\end{align*}
Use the single equation \(qG(t,x)=1\). Its scheme is the principal open set \(D(G)\), with \(q\) uniquely specified. The section \(x=0,q=1\) holds identically. Apply Theorem~\ref{thm:integral} and the same middle-mode unimodular coordinate change as above. This section certifies equality in the rank bound over every field and the integers.

Each field fiber contains the origin and is a nonempty dense open subset of affine space, including after algebraic closure. It is geometrically integral and rational, of dimension \(d=k+4\), and the family is relatively smooth since it is open in affine space over the parameter line. Over \(\R\), \(G\ge1\), so projection to the parameter and \(x\) coordinates is an analytic isomorphism with inverse the graph of \(q=1/G\). At rational parameters, rational \(x\) give dense rational points.

Over the integers, the positive unit \(G\) must equal one. Hence \(a=c=0\) and \(H=0\). The square terms force \(b\in\{0,1\}\); for \(b=0\), \(z=h=0\), and for \(b=1\), \(Q(t,z)=0\) with arbitrary \(h\). This proves the dichotomy by the exact polynomial decoder.

For every prime \(p\ne3\), take \(a=1,c=0\) and other coordinates zero, so \(G=3\). For \(p=3\), take \(a=0,c=1\), giving \(G=4\). These points lift over the \(p\)-adic integers by \(q=1/G\) and differ from the supplied section modulo \(p\). Varying \(a\) within its residue class gives infinitely many such lifts. Take the canonical ordered encoding at each prime. Reducing to all prime powers and applying the Chinese remainder theorem coordinatewise gives compatible lists for all moduli; their product factors can likewise be combined. Reduction to a prime divisor and decoding separates every such second list from the supplied one even after forgetting order. A shorter list modulo any \(m>1\) would contradict the field rank bound on reduction to a prime divisor.
\end{proof}

\paragraph{The arithmetic distinction.}
Every negative instance therefore fails a modular local-to-global test for a second integral list. The compatible modular lists need not be reductions of one integral list. The real family and section have the same analytic description on both sides of the decision problem. This is a result about integral points on nonproper open varieties, not a failure of the Hasse principle for rational points.

\paragraph{Exact local lifting counts.}
For a fixed parameter each unordered solution modulo \(p\) has precisely \(p^{d(j-1)}\) lifts modulo \(p^j\), for every \(j\ge1\). All \(d\) free coordinates lift independently and \(q\) is forced since \(G\) is a unit modulo \(p\). The order cover identifies these solutions with actual unordered lists over these local rings. The number of starting residue-field solutions may depend on the parameter.

\paragraph{No recursive height bound.}
For undecidable \(W\), there is no total computable bound in \(t\) on the maximum absolute array entry needed for a smallest second list on positive instances. Such a bound would permit finite enumeration and exact checks of minors and summation, together with exclusion of the supplied unordered list. Any list passing those checks is an integral product list by the global encoding and connectedness argument. The same conclusion holds for bounds on explicit factor heights.

\section{A single line with noncomputable worst-case output growth}
Fix an effective binary language of programs on blank input with a universal interpreter and a literal data field. A program printing \(f(n)\), for any fixed total computable function \(f\), can be described in \(O_f(1)+O(\log(n+2))\) bits by including \(n\) in binary. Encode a program word by the positive integer whose binary expansion is a leading one followed by that word.

\begin{theorem}\label{thm:growth}
There is one tensor line as in Theorem~\ref{thm:smooth} for which the following function eventually exceeds every total computable function of \(n\): among the positive parameters of at most \(n\) binary digits admitting a second list, maximize the minimum binary output length of a second list (empty maximum zero). This holds for literal arrays and separately for integer product factors in ordinary signed binary.
\end{theorem}
\begin{proof}
The graph of blank-input programs halting with a nonnegative integer output \(v\) is computably enumerable. Its multivariate Diophantine representation gives a fixed equation with parameters \(t,v\) and nonnegative witnesses. Replace \(v\) by a sum of four squares of additional integer coordinates, and replace the nonnegative witnesses likewise. Include all these coordinates among the \(z\) in Theorem~\ref{thm:smooth}. Thus on each second integral list, \(v\) is a fixed polynomial of its decoded coordinates. Determinism ensures the same \(v\) for every witness, regardless of the free coordinate \(h\).

The decoder uses the fixed anchor functional and the row-zero entries. Undoing the fixed unimodular middle-mode change is linear. Hence \(v\) is a fixed polynomial of the list entries, also after substituting products of integer factors. For either representation of total binary length \(L\) one obtains by bounding monomials
\[
 \log_2(1+v)\le C(1+L),
\]
where \(C\) depends only on the construction. Even if the parameter is an extra input, the bound \(C(1+L+n)\) suffices. For any total computable \(f:\mathbb N\to\mathbb N\), hardwire \(n\) in a program printing \(2^{(n+f(n)+1)^2}\). For all sufficiently large \(n\), its encoded parameter has at most \(n\) bits. This positive instance forces \(L>f(n)\) for every second list, by the displayed bound. The same fixed line and interpreter work for all \(f\).
\end{proof}
The supplied list has length \(O(n+1)\), since its entries are fixed integer polynomials. The growth conclusion is for explicit second lists on the positive domain and makes no assertion about compressed representations.
\section{Arithmetic universality inside one fixed tensor}
Changing a tensor is unnecessary if one asks which values occur in selected entries of its shortest lists. The common term in \eqref{eq:canonical} is uniquely identifiable without order advice by the selector \eqref{eq:decoder}.

\begin{theorem}\label{thm:fixed}
For every computably enumerable relation \(R\subseteq\mathbb Z^\ell\) containing zero there is one integral tensor, a supplied shortest integral list and \(\ell\) designated entries of its distinguished term, such that:
\begin{enumerate}
\item The joint image of these entries on shortest unordered integral lists is precisely \(R\).
\item The coordinate map of the unordered scheme to \(\mathbb A^\ell_{\mathbb Z}\) is smooth and surjective, with geometrically integral rational fibers of constant positive dimension. Over \(\R\) it is analytically equivalent to a Euclidean coordinate projection. Every rational tuple has a rational lift.
\item Every tuple lifts over every field, every nonzero finite commutative ring with identity, and the profinite integers. Profinite lifts have compatible reductions to all integer moduli.
\end{enumerate}
The integral rank and rank over every field are the same. The selected coordinates are also given by fixed permutation-invariant quadratic polynomials on lists.
\end{theorem}
\begin{proof}
Represent \(R\) as the integral projection of \(Q(u,z)=0\) for a fixed integer polynomial. For signed free variables use the Diophantine representation of pairs of nonnegative vectors whose difference belongs to \(R\), impose the difference equations, and replace nonnegative witnesses by sums of four squares. Combine equations by summing their squares over the integers. Adjoin a completely unused witness coordinate to the variables after forming the polynomial \(Q\). Since zero belongs to \(R\), one can find a witness there by enumeration and translate that witness to zero. The unused coordinate remains entirely unconstrained by \(Q\).

Introduce two free coordinates \(a,c\) and invert
\[
 G(u,z,a,c)=1+2Q(u,z)^2+2a^2+3c^2.
\]
Apply Theorem~\ref{thm:integral} with no base parameters to \(qG=1\). The origin with \(q=1\) gives a supplied list and certifies the rank, including over all fields. Over the integers a positive unit equals one, so \(Q=0,a=c=0\) and the image of \(u\) is exactly \(R\). The first row of \(P\) in the distinguished term \(P\otimes g\) contains the input variables \(u\) literally, while \eqref{eq:decoder} reads each by a symmetric quadratic formula.

The coordinate map is the projection of the principal open set \(D(G)\) inside the trivial affine bundle over \(\mathbb A^\ell\). For any tuple \(u\) over any field, set the auxiliary witness \(z=0\). Try \(a=c=0\); if \(G=0\), changing \(a\) to one adds two, and changing \(c\) to one adds three. At least one increment is nonzero in every characteristic. Every geometric fiber is therefore a nonempty open subset of affine space; smoothness, surjectivity, geometric integrality and rationality follow. Over the reals \(G\ge1\), so projection to \((u,z,a,c)\) gives an analytic isomorphism with Euclidean space, commuting with projection to \(u\). Rational lifts follow by the same positivity.

Over a local ring, make the choices in its residue field (lifting zero and one); a nonzero residue for \(G\) ensures \(G\) is a unit, so \(q=1/G\) exists. A nonzero finite commutative ring is a finite product of local rings. Combine the choices in those factors, using the same canonical ordering. Over the profinite integers \(\widehat{\mathbb Z}=\prod_p\mathbb Z_p\), choose at each prime and reduce. The lists are actual products by the encoding, and any shorter list would contradict the rank bound after reduction to a residue field. The symmetric selector works over disconnected bases even if the distinguished position varies locally. Minimal-length assertions exclude the zero ring.
\end{proof}

\paragraph{One universal relation.}
Fix an acceptable program enumeration \((W_e)_{e\ge0}\) of computably enumerable subsets of \(\mathbb Z\) and set
\[
 R=\{(0,0)\}\cup\{(e+1,v):e\ge0,\ v\in W_e\}.
\]
By Theorem~\ref{thm:fixed} the tensor is fixed independently of the set being queried. Prescribing its first selected entry to be \(e+1\) makes the possible second-entry values precisely \(W_e\), while every pair lifts locally.

\paragraph{Congruences of the actual integer image.}
A slice can have a proper undecidable integer image meeting every residue class: start with all integers except the positive powers of two \(2^j\) for \(j\ge0\), and put back \(2^j\) exactly when \(j\) belongs to a fixed computably enumerable undecidable set. Membership at powers of two recovers the set, and every residue class contains a negative integer. Even reducing the actual global image, not just considering lists over finite rings, gives every residue class.

\section{A fixed matching problem in the effective analytic hierarchy}
For one fixed tensor and two selected coordinate functions \(L,M\), a chain from \(n\) means an infinite sequence of shortest unordered integral lists \(y_0,y_1,\ldots\) satisfying
\[
 L(y_0)=n,\qquad M(y_j)=L(y_{j+1})\quad(j\ge0).
\]
This is a matching problem on sequences of lists, not a Euclidean path problem.

\begin{theorem}\label{thm:chains}
There is one tensor as in Theorem~\ref{thm:fixed} with two selected entries such that the set of integer starting values admitting an infinite matching chain is \(\Sigma^1_1\)-complete under computable many-one reductions. For the same tensor, appropriate prescribed first entries realize every computably enumerable subset of \(\mathbb Z\) as second-entry images. Over the reals and every nonzero finite ring, every starting value admits a chain.
\end{theorem}
\begin{proof}
We use the effective tree normal form, namely the \(\Sigma^1_1\)-completeness of existence of an infinite branch of uniformly presented recursive trees of finite sequences of natural numbers; see Hirst and Lempp~\cite{HL}. For clarity, one can use a uniform primitive recursive family: for an existential function quantifier followed by an arithmetic formula, Skolemize existential number quantifiers by additional functions, respecting their dependencies, and code the functions as one. This yields universal terminating oracle tests on total functions. A finite string of length \(s\) passes if none of the first \(s\) tests rejects within \(s\) computation steps using only available coordinates. A failed test persists under extension. Therefore a total branch passes exactly when every test accepts. Bounded simulations give the stated uniform primitive recursive tree construction.

Encode pairs \((e,\sigma)\) of tree indices and finite strings by distinct positive even integers, with computable decoding. Include in a relation the edges from one node code to its one-symbol extension in the same tree, requiring both nodes to belong to that tree. Add the edge \((0,0)\) and all edges \((2j+1,v)\) for \(j\ge0,v\in W_j\). This is one computably enumerable relation containing zero. Apply Theorem~\ref{thm:fixed} to its two coordinates.

A chain from the code of the root stays in the even tree codes and in the same tree, so such a chain exists precisely for an infinite branch; each traversed edge has an actual shortest integral list realizing it. Conversely existence of a chain is an existential quantification over an infinite sequence of finite integer arrays, with arithmetic sum equations, minors, and matching tests; the exact integral theorem ensures that these describe actual shortest lists. It is thus \(\Sigma^1_1\). Odd starting codes give the asserted images. Local surjectivity gives chains over the reals and nonzero finite rings by lifting a constant pair \((n,n)\).
\end{proof}

\paragraph{Finite compatibility does not imply an infinite chain.}
The recursive tree of strictly decreasing sequences of natural numbers has branches of every finite length but no infinite branch. The uniform family can include this tree. Its code at the empty sequence is thus one starting integer on the fixed tensor with every finite chain length and no infinite chain. The infinitely many children of the root are why finite-branching compactness does not apply.

\paragraph{Where the complexity enters.}
A single prescribed pair of entries is a computably enumerable feasibility question. So is the existence of a chain of any prescribed finite length, by enumeration of finite witnesses. The higher completeness only concerns the infinite sequence of matching lists. It is the classical effective tree theorem that supplies the complexity; the tensor construction implements that edge relation by two entries of one summand.

\paragraph{Exact lifting counts and selector degree.}
In any nonzero finite local ring \(A\) with maximal ideal \(\mathcal M\), fix a tuple \(u\in A^\ell\) in Theorem~\ref{thm:fixed}. Let \(d\) be the dimension in the free coordinates \((z,a,c)\). Above any residue list at \(\bar u\), exactly \(|\mathcal M|^d\) unordered lists lift with that prescribed \(u\): each free coordinate lifts independently and the inverse coordinate is forced. This uses the canonical ordering over local rings. No parameter-independent starting count is asserted.

On an ambient ordered list space, every permutation-invariant affine linear scalar functional has the form \(c+\sum_i\lambda(S_i)=c+\lambda(T)\) on the sum fiber, because transpositions equate the coefficient functionals. It is constant on a fixed tensor. Thus the symmetric quadratic decoder has minimal degree among ambient permutation-invariant polynomial formulas for any nonconstant readout.

The format of the one fixed tensor can be very large; no small-format claim is made. Only the requested coordinates vary in the reductions, and they require no advance enumeration of a tree or decompositions.
\section{Arithmetic from matching alone}
Fix the tensor of Theorem~\ref{thm:chains}, using an acceptable enumeration of programs enumerating sets. In particular an index for a program with specified finite data is computable from those data. Retain the unused witness coordinate in the source. For a nonzero commutative ring \(A\) with identity, let \(\mathcal M_A\) have as elements the unordered shortest lists of product arrays over \(A\), with only the binary relation
\[
 E(x,y)\quad\Longleftrightarrow\quad M(x)=L(y).
\]
Equality of lists is logical equality. The language does not name the selected entries, tensor coordinates, baseline decomposition, ring operations, or any order. The tensor and the two selectors are fixed.

\begin{theorem}\label{thm:logic}
The structure \(\mathcal M_{\mathbb Z}\) interprets standard arithmetic without parameters. Its first-order truth problem is computably many-one equivalent to true arithmetic. Its monadic second-order truth problem with full semantics is computably many-one equivalent to truth in second-order arithmetic. These latter translations preserve every fixed prenex level of set quantification with first-order matrix.
\end{theorem}
\begin{proof}
\emph{Recovering the sources.}
Identify two lists \(x,y\) by the formula
\[
 \forall t\;(E(t,x)\leftrightarrow E(t,y)).
\]
This is exactly equality of \(L(x)\) and \(L(y)\): some odd program row enumerates all integers, so \(M\) is onto. The quotient therefore represents the set \(V\) of integers occurring as source values. Define \(w\in N(v)\) if a representative of \(v\) matches a representative of \(w\). This is the original row at \(v\) intersected with \(V\). Every formula about vertices and rows translates over lists using the defined equality.

The set \(V\) is infinite and c.e.; the restricted rows are uniformly c.e. in their vertex codes. Infinitude follows because the odd program codes include infinitely many distinct singleton rows. Choose an odd code \(d\) for a program with an empty row. Then \(d\notin V\). For any c.e. subset \(B\subseteq V\), take an odd program code enumerating \(B\cup\{d\}\). This code is active, and its restricted row is precisely \(B\), including when \(B\) is empty. The choice can be made effectively given a program for \(B\); the interpreting formulas use neither \(d\) nor oddness.

\emph{Coding binary relations.}
Define \(\operatorname{Pair}(p,x,y)\) if there exist vertices \(a,b\) such that
\[
 N(a)=\{x\},\qquad N(b)=\{x,y\},\qquad N(p)=\{a,b\}.
\]
All these are first-order assertions about neighborhoods. Allow coincidences. The intersection of the rows of the neighbors of \(p\) is \(\{x\}\), and their union is \(\{x,y\}\), recovering the ordered pair without ambiguity, also on the diagonal. Such a code is effectively produced by three finite row constructions from the given vertex codes. Define each row vertex \(r\) to code a binary relation by
\[
 B_r(x,y)\quad\Longleftrightarrow\quad \exists p\in N(r)\;\operatorname{Pair}(p,x,y).
\]
Every c.e. binary relation on \(V\) is represented: enumerate one code per pair in that relation and represent the resulting c.e. set by a restricted row. Unique decoding prevents extraneous pairs.

\emph{Defining finite rows.}
A row \(S\) is finite exactly if no coded \(B_r\) is the graph of a total injective nonsurjective self-map of \(S\). Being such a graph is first-order, including exclusion of pairs outside \(S\times S\). If \(S\) is infinite, enumerate it without repetition and map each element to the next; this c.e. graph misses its first element and is among the coded binary relations. Conversely the finite pigeonhole principle rules out such an injection on a finite row.

\emph{Interpreting arithmetic.}
The interpreted number domain is the finite rows, modulo existence of a coded bijection. Every finite cardinal occurs, and every needed finite binary relation is coded. Empty and singleton rows represent zero and one. The addition formula asserts that the result row partitions into two rows bijective to the inputs. The multiplication formula asserts existence of coded maps from the result row to the two input rows that jointly hit every ordered pair exactly once (and have no pairs outside their prescribed domain and range). Empty factors are allowed. All assertions are first-order, and the quotient is precisely \((\mathbb N,0,1,+,\times)\). No parameters have appeared in the formulas.

In the reverse direction, a list has a canonical natural-number code obtained by sorting its integral arrays. Validity, equality and matching are arithmetic by the sum and minor conditions and the integral theorem. Translation into standard arithmetic is effective, proving the claimed first-order equivalence.

\emph{Set quantification.}
Expand set equality by extensionality. Given a unary predicate on lists, define its induced subset of numbers by declaring that a number belongs if some list representing that finite cardinal belongs to the predicate. This is a first-order formula with the predicate as parameter. Every subset of numbers occurs, by taking the lists representing its elements. Thus both existential and universal set quantifiers translate directly. In reverse, restrict arbitrary subsets of natural numbers to canonical list codes; every subset of lists is represented in this way. Neither translation adds set quantifiers to a first-order matrix. The translations preserve each specified prenex prefix of set blocks and give the equivalence of unrestricted full truth.
\end{proof}

\begin{theorem}\label{thm:decidable}
All infinite local rings, all infinite fields, and \(\widehat{\mathbb Z}\) give the same decidable first-order theory of matching for this tensor. A sentence of quantifier rank \(k\) has that same truth value in every nonzero finite ring of size at least \(2k\). The common first-order theory of all nonzero finite rings in this matching language is decidable.
\end{theorem}
\begin{proof}
In each ring listed, every pair in \(A^2\) has at least \(|A|\) distinct lists above it: choose a lift of the pair as in Theorem~\ref{thm:fixed}, and vary the unused witness freely. Its value is recovered from the distinguished term by a symmetric selector, making these lists distinct also over disconnected bases.

For a finite tuple of lists, record its equality pattern and the equality pattern of the joint \(L,M\) labels. These patterns determine all atomic formulas in the matching language. Adding a variable may repeat an existing list, or choose a fresh list with any consistent pair of labels. In an infinite ring every such extension exists. In a finite ring of size at least \(2k\), before round \(j+1\) with \(j<k\), at most \(2j\) labels and \(j\) lists are in use. There is room for two new labels and for a fresh list at a previously used pair. Thus the same pattern extensions are available for a sentence of rank \(k\). Recursion over the finitely many possible extensions decides its truth by starting with the empty pattern; bound variables may be renamed along each branch. For rings of size less than \(2k\), enumerate finite operation tables, check the ring axioms, and enumerate product lists of the certified length. This finite procedure together with the common large-ring truth value decides validity over all nonzero finite rings. There are arbitrarily large finite fields.
\end{proof}
The contrast is already visible in \(\exists x\,\forall y\,\neg E(x,y)\). Over the integers, some list ends at the inactive code \(d\). Over the listed local bases every label is a source label, so this sentence is false. The result concerns the matching language alone; it does not add ring operations to that language.

\section{Universality by shared summands}
We now dispense with selected entries, ordering, and direction. On shortest unordered lists of a fixed tensor, use the single symmetric relation
\[
 X\sim_h Y\quad\Longleftrightarrow\quad X\ne Y\text{ and }|X\cap Y|\ge h.
\]
Here the intersection counts equal whole rank-one arrays. The relation is invariant under simultaneous invertible transformations in the three factors. A clique expansion replaces each vertex of a graph by a nonempty clique and every edge by all edges between the corresponding cliques. The line graph has one vertex per edge of the original graph, with distinct edges adjacent when they have a common endpoint.

\begin{theorem}\label{thm:overlap}
For every nonempty computably enumerable bipartite graph \(B\) on two copies of the natural numbers (ignoring isolates) there is an integral three-way tensor and a positive integer \(h\) whose shortest integral lists with relation \(\sim_h\) form the clique expansion of the line graph of \(B\), with countably infinite cliques. Over every infinite field the graph is instead the expansion of the line graph of the complete bipartite graph on two copies of that field, with clique cardinality the field size. Over a field of order \(q\) every pair occurs with at least \(q\) representatives. The unordered scheme retains the smooth projection and real analytic trivialization of Theorem~\ref{thm:fixed}. If every nonisolated vertex of \(B\) has degree at least two, its underlying uncolored graph is first-order interpretable without parameters in the integral overlap graph.
\end{theorem}
\begin{proof}
Translate the labels of one known edge so that it maps to zero, and apply Theorem~\ref{thm:fixed} with an unused witness. We modify the matrix section before forming the private tensor. Write \(m\) for the old direction count. Two distinct basis coefficients of \(P-A\) are the endpoint labels up to fixed translations: take the free input positions of row zero from the split integral basis in Section 8. Pair changes do not touch that row, and projection onto the old block undoes padding tags. Choose the particular matrix with zero free coordinates. The two resulting lifted old basis products have zero anchor restrictions on both sides.

We want equality of either of these two coefficients to determine substantially more equal summands than all other original coefficients together. Duplicating a basis direction would destroy separation and independence. Instead we enlarge its support as follows.

\emph{Integral enlargement for one coefficient.}
For the chosen product \(uv^\top\), take fresh row and column spaces \(U,V\) of dimension \(n>\max(m,20)\). Permit the additional split integral direction blocks
\[
 U\otimes V,\qquad \langle u\rangle\otimes V,\qquad U\otimes\langle v\rangle .
\]
Extend the particular matrix by zeros. Fix fresh rows to vanish on old anchor columns and fresh columns to vanish on old anchor rows. Minors against an anchor entry one force all new factor coordinates to vanish at rank one, even over rings. Conversely old feasible rank-one matrices extend by zeros. The mixed blocks split over the integers because \(u,v\) are primitive. Use disjoint new coordinates for the two selected products, fixing their mutual cross blocks to zero.

Put the integral square basis of Section 8 on \(U\otimes V\). Choose fresh unimodular binary bases \((p_i)\) of \(U\) and \((q_j)\) of \(V\) using the center rule, avoiding all square factor lines in every characteristic, including the three short codes on the side with the exceptional vector. The bound \(2^n-1>(n+1)(n^2+3)\) suffices. Let \(C_{ij}\) be one if \(i-j\) is zero or one modulo \(n\), and zero otherwise. Define
\[
 P_j=\sum_i C_{ij}p_i,\qquad Q_i=\sum_j(1-C_{ij})q_j.
\]
Add the products \((u+P_j)q_j^\top\) and \(p_i(v+Q_i)^\top\). Replace the old product by \((u+p)(v+q)^\top\), with \(p=\sum_i p_i\) and \(q=\sum_j q_j\).

Projection onto the old block and then the two mixed blocks proves that the resulting list is an integral basis. Pure factor lines are separated by the fresh bases. On mixed lines the old part fixes the proportionality scalar, and the cyclic supports of the new vectors, of sizes two and \(n-2\), are distinct and proper in the respective unimodular bases. The two disjoint enlargements are distinguished by their new supports. These observations work in every characteristic and none of these factors has nonzero restricted anchor support. The rank and scheme recovery proofs therefore apply unchanged.

If the original coefficient was \(s\), projection shows the tilted term has coefficient \(s\) and both mixed families have coefficients \(-s\) to make the fresh mixed blocks zero. Square contributions cancel exactly:
\[
 \sum_j P_jq_j^\top+\sum_i p_iQ_i^\top=pq^\top.
\]
Consequently every new square coefficient is zero, in all characteristics including two.

\emph{Exact overlap.}
Each direction contributes two canonical terms. The private-row/common-column projection of a first mixed term identifies its label \(i\) by the fixed nonzero marker \(a_i\otimes v_i\otimes e_i\); the second term is marked similarly by the common-row/private-column projection. Only the common term has neither marker. Within a label, equality of either term is exactly equality of its coefficient, because a fixed primitive product multiplies its scalar variable; over fields it is nonzero and over local rings a unit coordinate gives cancellation. Distinct lists have different common terms by injectivity of the matrix parametrization. Let \(j\) be the number of their agreeing endpoint labels and \(b\) the number of agreeing old coefficients outside the two templates. Then
\[
 |X\cap Y|=4n^2+2(2n+1)j+2b,\qquad 0\le b\le m-2 .
\]
The threshold \(h=4n^2+2(2n+1)\) tests precisely at least one agreeing endpoint. Each realized pair has infinitely many integral witnesses by the unused variable; over an infinite field each has exactly the field cardinality, by the same variable and finite format. The older scheme and lifting descriptions still hold since feasible matrices merely extend by zeros. This proves the clique expansion statements.

\emph{Interpreting the bipartite graph.}
If the graph has minimum degree two after discarding isolates, equality of closed neighborhoods in the overlap graph identifies exactly the copies of one edge. Nonincident edges cannot have equal closed neighborhoods. For distinct incident edges, another edge through the unshared endpoint of the first misses the second, by bipartiteness and the minimum degree. Thus the quotient is its line graph. For two adjacent edges their common endpoint has full star equal to the intersection of their closed neighborhoods, since an edge meeting both away from that endpoint would form a triangle. Every star occurs, and different vertices give different stars. Represent vertices by adjacent edge pairs modulo equality of these stars, and join distinct vertices precisely when the stars intersect. These are parameter-free first-order formulas on the original overlap graph.
\end{proof}
\paragraph{Robustness.}
The threshold can be any integer from \(4n^2+2(m-2)+1\) to \(h\); for the fixed source the interval grows without bound as \(n\) grows. The construction uses many constant summands and does not claim a uniform lower bound on the interval width relative to rank.

\section{Arithmetic in an unmarked overlap graph}

\begin{theorem}\label{thm:unmarked}
For one fixed integral three-way tensor and a fixed overlap threshold, first-order truth in its integral overlap graph is computably many-one equivalent to true arithmetic; full monadic second-order truth is computably many-one equivalent to truth in second-order arithmetic. Every computably enumerable directed graph on the natural numbers is definable on the interpreted number domain by a formula computable from its enumeration index. The same overlap comparison has a common decidable first-order theory over all infinite fields and all infinite local rings. Sentences of depth \(k\) stabilize to that theory over finite local rings of size at least \(2k\).
\end{theorem}
\begin{proof}
Construct a computably enumerable bipartite graph as follows. Begin with vertices for the natural numbers. For each true tuple in ternary addition or multiplication, make a distinct tuple vertex and link it to each of its three arguments by a path of length two with a fresh position vertex, even for repeated arguments. Number and tuple vertices occupy the same side of the bipartition. Give addition and multiplication tuple vertices degrees four and five, respectively, and the three position vertices degrees six, seven and eight. To raise a degree by one, add an edge to one vertex of a fresh four-cycle, color the cycle appropriately, and use disjoint cycles. The new cycle vertices have degrees two and three. Number vertices have infinite degree. The graph is computably enumerable, bipartite, and has minimum degree two; finite descriptions can be coded by natural numbers separately on each side.

Apply Theorem~\ref{thm:overlap}. In the recovered uncolored graph, degree at least nine specifies number vertices, and the exact indicated degrees specify tuple and position types. Addition and multiplication are defined by the corresponding three paths, with the position degrees distinguishing arguments. Repeated arguments are allowed because positions are fresh. Zero and one are definable as the additive and multiplicative identities. For a computably enumerable directed graph with a given enumeration index, prescribe its edge relation on the number domain by the arithmetic formula asserting that some finite execution prints the pair, or use the universal Diophantine representation with that index as a definable numeral. This yields the stated uniform definability.

The vertex interpretation uses pairs of edge representatives. Full unary set quantification on lists nevertheless suffices: each edge of the underlying graph meets at most one number vertex. Represent a subset of numbers by marking lists whose edge classes meet those numbers. Decode membership of a number by whether its star contains an edge class represented by a marked list. Every subset arises this way; arbitrary marked sets induce subsets by the same formula. This gives the forward monadic second-order translation. In the reverse direction, sorted integer array lists have arithmetic codes; validity and overlap are arithmetic by the integral construction and finite sums/minors. Arbitrary sets of list codes are obtained by restricting subsets of natural numbers to valid canonical codes. The reverse translations are therefore effective, in first- and full monadic second-order logic.

Over a nonzero local ring the order cover is trivial on its points up to a single permutation. The term markers and equality of their coefficient variables are still exact using primitive local units. Every endpoint pair occurs with at least as many distinct lists as ring elements by varying the unused coordinate. The equality-pattern argument of Theorem~\ref{thm:decidable} now applies to adjacency of distinct lists with equal first labels or equal second labels. Before each of \(k\) choices at most \(2k\) labels and \(k\) lists are needed; the same pattern extension argument works over infinite rings of the stated types and finite local rings of size at least \(2k\). This decides the common theory without interpreting the labels in the language.
\end{proof}

\paragraph{Intrinsic comparison and limits.}
The replacement distance between lists of equal length is the number of summands left unmatched after pairing identical arrays, equivalently half the cardinality of their symmetric difference. It is a metric on these lists. The interpretation therefore uses just a fixed closed distance bound with equality excluded. This test is invariant under simultaneous invertible mode changes, mode permutations and reordering. No norm, entry selector, or distinguished summand occurs in the language.

The graphs realized literally in Theorem~\ref{thm:overlap} are clique expansions of bipartite line graphs, not arbitrary graphs: an edge cannot have three pairwise nonadjacent neighbors. Arbitrary computably enumerable relations on numbers occur by interpretation. The fixed threshold is additional structure; a pure set with equality would not retain it.

Over disconnected bases, left labels may agree in one factor and right labels in another, and term permutations can vary by component. The count of globally equal arrays is not the sum of component counts. Thus the overlap decidability result is stated for local rings and fields; the earlier all-finite-ring result of Theorem~\ref{thm:decidable} concerns the distinct directed matching construction. The present proof uses the integral basis/recovery and open-set encoding, plus the explicit incidence graph. It does not require computing a decomposition, recognizing its selected entries, or solving an infinite-chain problem.
\section{Universality of symmetry orbits at a fixed relative distance}
For a fixed tensor and its shortest unordered lists, write \(d(X,Y)=r-|X\cap Y|\), with \(r\) the known length, and let \(D\) be the diameter of this replacement metric. For a fixed fraction \(\eta\), join distinct lists when \(d(X,Y)\le\eta D\). The diameter here is that of the replacement metric, not the path metric of the resulting graph.

\begin{theorem}\label{thm:orbits}
For one fixed integral three-way tensor of known rank with a supplied shortest integral list, the replacement graph at relative cutoff \(\eta=2/3\) has the following properties.
\begin{enumerate}
\item Over \(\mathbb Z\) its graph-theoretic diameter is three. The problem whether two given lists belong to the same orbit under the abstract graph automorphism group is \(\Sigma^1_1\)-complete under computable many-one reductions, even restricted to adjacent distinct lists.
\item The graph interprets standard arithmetic without parameters. Its first-order and full monadic second-order truth problems are respectively equivalent to true arithmetic and full second-order arithmetic.
\item Over every infinite local ring the graph is vertex-transitive and has a common decidable first-order theory. Over every nonzero finite local ring its graph-theoretic diameter is two, and a sentence of quantifier rank \(k\) stabilizes to that common theory at ring size at least \(2k\).
\end{enumerate}
These conclusions hold simultaneously for all cutoff fractions \(3/5\le\eta\le4/5\).
\end{theorem}
The inputs to the orbit problem are two actual finite lists, not a program for a graph or a prescribed trajectory. Quantification over an entire automorphism remains essential.

\begin{proof}
\emph{Constructing an uncolored graph.}
Enumerate programs printing ordered pairs of natural numbers; ignore duplicate pairs and allow loops. Every index specifies a directed graph even if the program prints nothing. Construct a connected bipartite block for each index. Give it a right root and one left object vertex per natural number, connecting the root to every object. Each emitted directed edge \((i,j)\) receives a left record vertex, joined by two distinct paths of length two to objects \(i,j\) with fresh right intermediates (also for loops). Give records degree four and the source and target intermediates degrees five and six. Give each object ten additional incident edges. Each added edge connects to one vertex of a fresh four-cycle, using the appropriate bipartition. Auxiliary cycle vertices have degrees two and three. Distinct vertices have effective codes using their block, role and finite construction data; unused codes are isolates and are ignored.

Include exactly one arithmetic block based on Theorem~\ref{thm:unmarked}, with a right root joined to all its number vertices. Use degrees seven and eight for the addition and multiplication records and degrees nine, ten and eleven for the respective position vertices. Numbers have infinite degree. Blocks are disjoint at this stage.

Add a left hub and a right hub, each joined to every vertex on the opposite side, including the other hub. This gives a c.e. bipartite graph \(B\). Its hubs are exactly the vertices adjacent to every vertex on the opposite side, since each other vertex misses the vertices of other blocks. The minimum degree is at least two. All pairs of edges in its line graph are at distance at most three, using the hub spokes through same-side endpoints. Edges internal to distinct blocks have no common neighbor edge, so their distance is three.

\emph{Recognition and lifting.}
The bipartition up to reversal is definable by equality or existence of a common neighbor, since the hubs witness every same-side comparison. Universality toward the opposite side then defines the hubs. Delete both hubs before testing degrees. Connected components are the original blocks. In an ordinary rooted block the objects are exactly the root's neighbors; degree-four records, with their degree-five and degree-six intermediates, recover the directed edge relation. Every directed-graph isomorphism extends to a rooted-block isomorphism by matching records, paths and auxiliary cycles. None of this assumes the isomorphism is computable.

Arithmetic can be defined without using connectivity: in the graph with hubs deleted, the numbers are precisely vertices of degree at least twelve adjacent to a vertex of degree nine. Every number is a first argument in addition; the other neighbors of degree-nine vertices are the lower-degree record and auxiliary vertices. Ordinary blocks do not introduce degree-nine neighbors of this type. The arithmetic operations are recovered by their degree-marked tuple paths.

Apply Theorem~\ref{thm:overlap} to this graph using one translated edge to supply the origin and choose \(n\ge10(m+1)\). Set \(a=2(2n+1)\), \(c=2(m-2)+1\). The overlap formula for distinct lists with \(j\) matching endpoint labels gives
\[
 a(2-j)+1\le d(X,Y)\le a(2-j)+c,\qquad c<a/10.
\]
There exist pairs with neither endpoint matching over the integers and over every nonzero local ring. Hence \(2a+1\le D\le2a+c\), and
\[
 j\ge1\Longrightarrow d/D<11/20,\qquad
 j=0\Longrightarrow d/D>20/21.
\]
This proves the cutoff assertion: the resulting graph is exactly the clique expansion of the line graph. In particular inserting clique copies does not change distances between distinct edge classes, and the path diameter over \(\mathbb Z\) is exactly three. A literal rule of sharing just one summand would instead be trivial here because of the constant square terms.

Every automorphism of this graph induces an automorphism of \(B\) via the parameter-free star reconstruction in Theorem~\ref{thm:overlap}. Each list's edge class belongs to exactly its two endpoint stars. Conversely an automorphism of \(B\) lifts by any chosen bijections of corresponding countably infinite cliques; one may prescribe the image of a single list over its image edge.

For each index \(e\), choose a list \(x_e\) over the edge joining the left hub to the root of block \(e\). It can be computed by enumerating integer array lists of the known length, testing sum and minors, and reading the translated label coordinates by the symmetric decoder. The search terminates because the edge exists. An automorphism taking \(x_e\) to \(x_f\) must map hub endpoint to hub endpoint, root to root, and hence map the rooted blocks isomorphically after deleting the hubs. Conversely a directed-graph isomorphism allows a swap of those rooted blocks, fixing everything else, then lifts to an automorphism sending the prescribed list as desired. Distinct-index lists are adjacent by construction. The arithmetic interpretation and its monadic translation apply because no edge touches two number vertices.

Over infinite local rings, every pair of labels has exactly the ring cardinality of representatives, by the unused witness and fixed finite format. Independent permutations of the two label sets and bijections of their cliques act transitively. Over a finite nonzero local ring the complete bipartite line graph expansion has diameter two. The same equality-pattern argument as in Theorem~\ref{thm:unmarked} establishes the logical cutoff statements.

\emph{Completeness of the orbit problem.}
For the upper bound, quantify a function on canonical arithmetic codes of shortest lists and require it to be a bijection preserving and reflecting adjacency and mapping the first list to the second. These are arithmetic conditions; adjacency is computable using the equivalent fixed absolute overlap threshold. This gives \(\Sigma^1_1\) membership.

For hardness use the uniform trees of Section 13, adjoining an empty root if needed. In the Kleene--Brouwer linear order \(L\), extensions precede their proper prefixes, and other nodes are compared at the first difference by natural order. It is ill-founded exactly when the tree has an infinite branch: a branch descends; conversely along a descending sequence, after dropping the root, the first entries eventually stabilize by monotonicity. Removing a possible occurrence of that common prefix and repeating in the subtree produces an infinite branch.

Let \(P(L)\) be the order of finitely supported maps \(L\to\mathbb N\), comparing at the greatest position of disagreement. It has a least element, is effectively presented by finite lists of nonzero entries, and has infinitely many elements as \(L\) contains the root. Compare \(P(L)\) with the ordered sum of two copies of itself. For well-ordered \(L\), \(P(L)\) is a nonempty well order: a successor step adds a most significant coordinate, giving an ordered sum of copies of the preceding order indexed by \(\mathbb N\); at limits take unions of initial segments, starting with the singleton at zero. Doubling strictly increases its nonzero ordinal.

Otherwise split \(L=I+J\) with \(I\) the maximal well-ordered initial segment. The nonempty remainder \(J\) has no least element. Then \(P(J)\) is a countable dense order with a least and no greatest element: between distinct maps increase the smaller at a coordinate below their greatest position of disagreement, and increasing any coordinate gives a larger map. Its double is another countable dense order of the same endpoint type, so it is isomorphic by back-and-forth. Since \(P(L)\) is the ordered sum of copies of \(P(I)\) indexed by \(P(J)\), it too is isomorphic to its double. Both comparison orders are infinite and effectively presented; enumerate finite codes without repetitions to represent their strict orders as directed graphs on the natural numbers. Their program indices can be made distinct by inert instructions. The adjacent pair of lists constructed above is in one orbit if and only if the tree has a branch. This gives the many-one completeness, including the adjacent-list promise.
\end{proof}

\section{Symmetry groups and robustness}
Let \(H\) be the automorphism group of the integral graph constructed in Theorem~\ref{thm:orbits}, given the pointwise-convergence topology on permutations of discrete vertices. This topology has basic neighborhoods specified by finitely many images.

\begin{theorem}\label{thm:groups}
For every computably enumerable directed graph \(G\) on \(\mathbb N\), its full automorphism group is a topological retract of a one-point stabilizer in \(H\): for a program index \(e\) of \(G\), there are continuous homomorphisms
\[
 H_{x_e}\xrightarrow{\;\pi\;}\operatorname{Aut}(G)
 \xrightarrow{\;\iota\;}H_{x_e},\qquad \pi\iota=\mathrm{id}.
\]
\end{theorem}
\begin{proof}
An element of the stabilizer fixes the corresponding hub-to-root edge and hence restricts, via reconstructed objects, to an automorphism of the rooted block. This gives \(\pi\); the image of an object is determined by the images of two fixed lists over different incident edges, so the map is continuous. To define \(\iota\), choose cycle indices starting at the attached vertex and a numbering of the cycles attached to each vertex. Extend an automorphism of \(G\) by mapping records according to their directed pair, preserving positions, cycle numbers and indices, fixing the root and acting identically outside the block. These extensions respect composition. Fix a numbering by \(\mathbb N\) of the clique at each edge, and lift by keeping each list's clique number. This respects composition and fixes the supplied list over the marked hub edge. Each output image only depends on finitely many object images, giving continuity, and restriction recovers the original action.
\end{proof}

\paragraph{Computable groups.}
Every countably infinite group with a computable multiplication table on \(\mathbb N\) is such a retract. Make a directed graph with looped vertices for group elements. For each pair \((x,g)\), add a fresh unlooped vertex \(v\) and arcs \(x\to v\to xg\). Attach an outgoing path from \(v\) through \(g+1\) new vertices to a sink, using the natural-number code of \(g\). The unlooped vertices with a looped predecessor are exactly the pair vertices; their path lengths identify multipliers, even when \(xg=x\). Any automorphism on group elements therefore satisfies \(f(xg)=f(x)g\), so is left translation, and each such translation extends uniquely. The graph can be effectively numbered. Its automorphism group is discrete because fixing the identity forces the identity action.

\paragraph{Stability under errors in distance readings.}
Replace all replacement distances on the same list set by symmetric nonnegative readings \(\tilde d\) such that \(0.92d\le\tilde d\le1.08d\). The supremum diameter of the new readings has the same bounds relative to \(D\). Since the strict estimates above give
\[
 \frac{11}{20}\frac{27}{23}<\frac23<\frac{20}{21}\frac{23}{27},
\]
the graph at the two-thirds cutoff is unchanged simultaneously for all readings. The readings need not satisfy a triangle inequality. This is not perturbation stability of tensor entries or of the decomposition domain. Every bijection on the list set distorting all distances by at most eight percent therefore belongs to \(H\), by applying the argument to the pulled-back metric. Distinct graph orbits cannot be joined by such a rearrangement. The converse is not proved: clique permutations can change distances, so no analogous complexity statement for exact metric isometries is asserted.

\paragraph{What is fixed and what is quantified.}
Both input lists are obtainable by finite searches. The question quantifies over an arbitrary automorphism, potentially noncomputable, of a fixed countable graph. Restricting to computable automorphisms would change the problem. Over an infinite local ring every pair of lists lies in one graph orbit. In particular two distinct integral orbits become equivalent over the rationals, reals, complex numbers and \(p\)-adic integer rings with the same normalized test. The group retraction concerns the abstract comparison graph, not a linear transformation group of ambient tensor factors.
\section{Exact intersection universality}
We now change the tensor construction. The square terms in Theorem~\ref{thm:overlap} were constant on purpose. Here every term outside the two endpoint families identifies its entire integral list. This removes the threshold and recovers all replacement distances from an unweighted graph.
\begin{theorem}\label{thm:exact-intersection}
Let $B$ be a nonempty computably enumerable bipartite graph on two copies of $\mathbb N$, with isolates disregarded. There is an integer three-way tensor with known shortest length $r$ whose unordered shortest integral decompositions are indexed by $(e,k)$, $e\in E(B)$, $k\in\mathbb N$. For two different lists over edges $e,f$ the exact formula is
\[
 |X\cap Y|=242\,|e\cap f|.
\]
More precisely, each nonisolated vertex owns a disjoint set of 242 product arrays. A list consists of the two endpoint sets and $r-484>0$ arrays used nowhere else. The unordered decomposition scheme retains the smooth projection with rational geometric fibers and real analytic trivialization of Theorem~\ref{thm:fixed}. The intersection formula is asserted over the integers.
\end{theorem}
\begin{proof}
As before translate a fixed edge to the origin and use the principal open construction with a free unused witness. The two labels are the translated endpoint coordinates. All integral points, including different witnesses for the same labels, must be distinguished. We make three changes to the construction.

\emph{An integer coordinate with large gaps.}
Start with the circuit on the full source coordinates, including the inverse coordinate. Form a positive integer code $b$ by replacing each coordinate $z$ by $2z^2+z+1$ and combining successive positive codes by
\[
 (x,y)\longmapsto (x+y)^2+x+1.
\]
Include the original gate values as well. The first polynomial is injective on the integers by factoring differences, and its value is at least $|z|$. For a given sum the second code determines $x$, and the intervals for consecutive sums are disjoint. It dominates both inputs. Thus $b$ is injective on source points and bounds the original data. All intermediate values of this coding circuit are bounded in absolute value by a fixed multiple of $b$, by the displayed formulas. Use a positive dummy code if necessary.

Append $C=b^4$ by two squarings, a linear copy $C'$ of $C$, and a dummy multiplication $C\cdot 1$ with unconstrained output. Use the row $i$ of this last multiplication. On the normalized matrix section the free entry in row $i$ and column $C'$ is
\[
 T^*=b^8.
\]
Here $C'$ is a distinct column unused in the paired equalities, so the entry is neither a constrained corner nor a free cross corner of a paired rectangle. The additional gates have unique values over any ring and put no restriction on the original scheme.

Use exactly the integral direction basis of Section 8, including its padding, before making further changes. Choose the particular solution with free entries and free row-zero coordinates zero. In the expansion of $P-A$ the coefficient of the lifted direction of this free entry is $T^*$: projection to the old matrix recovers this elementary free entry without correction. Denote its basis product by $u_0v_0^\top$. Its anchor restrictions are zero. The two label directions similarly have their own coefficients from the independent row-zero inputs. Choose the circuit with these inputs distinct from all added gates.

Every remaining coefficient $s_i$ satisfies, on integral points,
\[
 s_i=\alpha_i b^8+R_i,\qquad |R_i|\le K_i b^6
\]
for fixed effectively obtainable integers $\alpha_i$ and positive $K_i$. Indeed each normalized factor coordinate has the form $ab^4+O(b^2)$ for a constant integer $a$: the only large new gate values are $C$, its copy and the dummy output, and the preceding square is $b^2$. Include all operations presenting the original equations, including final output copies, before forming the code. Row factors are gate values, zeros or ones. Thus their products have the displayed leading-term and remainder bounds, and the inverse integral basis calculation is a fixed integral linear map on differences. Absolute coefficient sums give effective constants. Choose a positive integer $\lambda_i$ with $\alpha_i+\lambda_i>2K_i$. Then the coefficient
\[
 s_i+\lambda_i T^*
\]
is injective on the entire set of integral points: if $b'>b\ge1$, then $b'^8-b^8\ge b'^7$, whereas the error difference is at most $2K_i b'^6$. This simultaneous separation uses discreteness; the same argument does not give injectivity on a real open set.

\emph{Changing all coefficients at once.}
Index the directions other than the tag $u_0v_0^\top$ and the two labels by $i$, writing them as $u_i v_i^\top$. Add fresh row and column coordinates $a_i,b_i$ for these indices only; here $b_i$ is a basis vector, unrelated to the positive code. Put $a=\sum_i a_i$ and $b_{\mathrm{col}}=\sum_i b_i$. Extend the particular matrix by zeros and add to the old direction lattice the direct sum of the blocks
\[
 \langle a_i\rangle_i\otimes\langle b_j\rangle_j,\qquad
 \bigoplus_i\langle u_0,u_i\rangle\otimes\langle b_i\rangle,\qquad
 \bigoplus_i\langle a_i\rangle\otimes\langle v_0,v_i\rangle.
\]
These are split integral submodules: each indicated pair is independent modulo every prime by the separated-basis construction of Section 8, so the maximal minors have gcd one, and integer row and column reduction gives the assertion. The new rows vanish at every rank-one point. On the old anchor columns each new row is a multiple of the ones vector but lies in the span of the restrictions of $v_0,v_i$; the anchor property forces zero. This also holds over rings, since $v_0$ restricts to zero and the other restriction is zero or a binary vector missing a position. The column argument is identical. An anchor entry one then forces the whole new row or column to vanish by the minors, and conversely zero extension always works.

Retain the old products except the tag. Use the additional products (outer products understood)
\[
\begin{gathered}
 (u_0+a)(v_0+b_{\mathrm{col}})^\top,\quad u_0b_i^\top,\quad a_i v_0^\top,\quad a_ib_j^\top\;(i\ne j),\\
 (\lambda_i u_i+a_i)(v_i+b_i)^\top,\quad u_i b_i^\top,\quad a_i v_i^\top.
\end{gathered}
\]
Together with the retained products these form an integral basis: read the old tag coefficient first, then the fresh square entries after subtracting its tilted term. The diagonal and off-diagonal square pivots are units. Remove their terms, then read the old remaining coefficients and the mixed blocks. This proves independence as well. At this intermediate stage factor lines may repeat.

On a feasible matrix the first tilted coefficient is $T^*$. All fresh square coefficients, including diagonal ones, are $-T^*$. Subtracting the diagonal terms therefore changes the old coefficient to $s_i+\lambda_i T^*$. The coefficients of $u_0b_i^\top,a_i v_0^\top$ are $-T^*$, and those of $u_i b_i^\top,a_i v_i^\top$ are respectively $\lambda_i T^*,T^*$. Hence each coefficient except the two labels is injective. Every factor is primitive, and its anchor restriction is zero or a scalar multiple of a single old restriction. No two such restrictions span the ones vector over a field.

\emph{Separating lines without constant terms.}
Apply a separate version of the enlargement in Theorem~\ref{thm:overlap} to every product $uv^\top$ of this intermediate basis. The fresh row and column spaces of different products are disjoint and have dimension ten on either side. Permit only the three additional blocks in that enlargement for each product, and fix all mutual cross blocks to zero. The new rows and columns are forced to zero by a missed anchor position of the corresponding old factor, as above, even when old factor lines coincide.

Use the ten-square basis from Section 8. On either side take the first fresh basis $C(v)$ by the center rule, with the same exclusions as for the seed before any enlargement. Order both bases by increasing binary code. Let $p_i,q_j$, $0\le i,j<10$, be the respective columns, $p=\sum_i p_i$, $q=\sum_j q_j$, and $U,V$ their basis matrices. Define
\[
\begin{aligned}
 R_{ij}&=\big((1+37i+97j+83ij+7j^2+19i^2)^3\bmod1009\big)-504,\\
 S_{ij}&=\big((3+23i+79j+41ij+17j^2+11i^2)^3\bmod1013\big)-506.
\end{aligned}
\]
Use least nonnegative residues. Put $P_j=UR_{\cdot j}$, $Q_i=VS_{\cdot i}$. In addition to the 100 square products use
\[
 (u+P_j)q_j^\top,\qquad p_i(v+Q_i)^\top,\qquad (u+p)(v+q)^\top,
\]
with the last product taken once, replacing the old one. Projections onto the old and mixed blocks again give an integral basis.

The following finite checks specify the remaining certificate. On each side append the ones column to $R$ or $S$. The gcd of each column and of each pairwise difference is one, ensuring that each mixed factor has a genuinely new component in every residue field and separating mixed lines on the same side of the same block. Distinct blocks are distinguished by their nonzero private supports. The pure lines have already been separated by the seed and fresh-basis checks.

For an old coefficient $s$, the tilted product has coefficient $s$ and the twenty mixed products have coefficients $-s$. The coefficients of the 100 square products are $s z_k$, where
\[
 \sum_{k=1}^{100}z_k B_k^{\mathrm{seed}}=U(R+S^\top-\mathbf1_{10}\mathbf1_{10}^\top)V^\top.
\]
Exact elimination gives $\min_k|z_k|=859171615105919176171640172006$. For reproducibility vectorize seed products in the original table order as columns, left index first within a product, and solve this displayed system by rational elimination and multiply back; the determinant is one. The accompanying exact certificate also tests all column and difference gcds. Only nonvanishing over the integers is required of the $z_k$.

All anchor restrictions are inherited or zero, so the integral rank and scheme theorem still applies. Each original coefficient now controls precisely 121 directions, all by nonzero integer multipliers. Each direction supplies two marked arrays in the private tensor. The marker argument of Theorem~\ref{thm:overlap} excludes every cross-label match. Distinct lists have different common terms. Thus every endpoint label contributes 242 arrays, shared exactly on equality of that label; all other arrays occur in just one list by injectivity. There are countably infinitely many integral witnesses for each edge by the unused variable, and no other lists. This proves the theorem.
\end{proof}
\paragraph{Characteristic qualification.}
The scheme realization holds after arbitrary base change. Both the large-gap argument and the nonzero-multiplier argument for intersection are specific to the integers: for example a nonzero multiplier can vanish in a residue field. The local transitivity conclusion of Theorem~\ref{thm:orbits} is not asserted for this new tensor.

\section{Exact isometries and permutations of actual products}
For each tensor of Theorem~\ref{thm:exact-intersection}, write $\mathcal X$ for its shortest integral lists and $\mathcal P$ for the rank-one arrays appearing in them. Regard $\mathcal X$ as a family of finite subsets of $\mathcal P$. Define $\Delta$ on $\mathcal X$ by joining distinct lists with nonempty intersection. No count beyond nonemptiness is used.
\begin{theorem}\label{thm:exact-symmetries}
Suppose the underlying bipartite graph has minimum degree at least two after removing isolates. Then $\operatorname{Isom}(\mathcal X,d)=\operatorname{Aut}(\Delta)$ as permutation groups on lists. Every such permutation lifts to a permutation of $\mathcal P$ preserving $\mathcal X$. The two permutation actions admit continuous split surjections in the pointwise convergence topologies,
\[
 \operatorname{Aut}(\mathcal P,\mathcal X)\longrightarrow \operatorname{Isom}(\mathcal X,d)\longrightarrow\operatorname{Aut}(B).
\]
The first kernel is the direct product of a symmetric group of degree 242 for each vertex and one of degree $r-484$ for each list. The second is the direct product of countably infinite symmetric groups, one per edge.
\end{theorem}
\begin{proof}
Distinct lists have distances $r-484,r-242,r$ according as their edges coincide, meet in one vertex, or are disjoint. The first case is exactly equality of closed neighborhoods by Theorem~\ref{thm:overlap}. Among the other pairs adjacency distinguishes the last two cases. Thus graph automorphisms preserve the metric; conversely the graph is defined by $0<d<r$.

The reconstructed stars give the second map. Its kernel freely permutes lists over each edge, and numbering each edge class gives a splitting by preserving the number. A vertex image is determined by the images of two lists over distinct incident edges, and the image under the splitting by the two endpoint images. Hence the maps are continuous.

For the first map classify products by the set of lists containing them. Singleton supports are exactly the private sets of $r-484$ products for each list; the other supports are the full reconstructed stars, different for distinct vertices and each with multiplicity 242. A permutation acting trivially on lists preserves precisely these classes and may permute freely within them. Conversely a graph automorphism permutes supports respecting multiplicities. Number each class and preserve the number under transport. This lifts the action homomorphically. A product image in this lift is determined by the image of a single list or two lists defining a star; conversely the induced image of a list depends only on its finitely many products. This proves the remaining continuity assertions.
\end{proof}
\begin{theorem}\label{thm:exact-orbits}
For one fixed integer tensor of known minimum rank, the following questions on two supplied shortest integral decompositions are each $\Sigma^1_1$-complete under computable many-one reductions, even for distinct lists sharing exactly 242 summands.
\begin{enumerate}
\item Does an exact replacement isometry take the first list to the second?
\item Does a symmetry of the simple nonempty-intersection graph do so?
\item Does a single permutation of the rank-one products in use, preserving the family of all shortest lists in both directions, do so?
\end{enumerate}
The graph has diameter three and interprets standard arithmetic without parameters. Its one-point stabilizers realize all the retracts of Theorem~\ref{thm:groups}. The exact metric has just three positive distances.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:exact-intersection} to the single two-hub graph in Theorem~\ref{thm:orbits}. Its clique expansion is again the line-graph expansion by countably infinite cliques. The marked hub edges are distinct for different indices and meet at exactly one endpoint. Representatives are computable by the same enumeration because all added coordinates are determined and the original labels are still decoded. Apply the reduction in Theorem~\ref{thm:orbits} and the equality and lifting of permutation groups in Theorem~\ref{thm:exact-symmetries}. For the upper bound a permutation on list codes preserving exact distance is specified by one existential function with arithmetic tests. The incidence lift gives the same answer even without an effective procedure for deciding membership in $\mathcal P$. All three positive distances occur, by repetitions over one edge, incident distinct edges and disjoint edges. The other assertions follow from the same graph reconstruction and equality of permutation groups.
\end{proof}
\paragraph{A stronger input promise.}
All representatives $x_e$ may be chosen in a single countable equilateral set at distance $r-242$. Even their intersection is identical for every distinct pair of representatives: it is the fixed set of 242 products belonging to the left hub. Thus the reduction survives a promise fixing the actual shared arrays in advance. The common intersection itself cannot decide the orbit.
\paragraph{Classification across different tensors.}
The construction also gives a uniform classification without marked points. Consider edge-enumeration presentations of nonempty simple bipartite graphs, under the promise that active vertices have minimum degree at least two. Compute a tensor from each index using a fixed universal Diophantine representation with the index substituted as a constant. Search for one edge to translate to zero and for a witness as in Theorem~\ref{thm:fixed}; these searches terminate on promised inputs. There is no running-time bound asserted.

The nonempty-intersection graphs of the resulting shortest lists are isomorphic precisely when the original bipartite graphs are isomorphic as uncolored graphs. One direction uses definable star recovery, the other lifts an isomorphism by arbitrary bijections of the infinite edge classes. The tensor dimensions need not be equal.

In particular the isomorphism problem for these intersection graphs on input integer tensors with supplied shortest length and a shortest list is $\Sigma^1_1$-complete on valid inputs. For hardness use one ordinary block from Theorem~\ref{thm:orbits} per directed graph, without hubs. Its right root is the only infinite-degree vertex on the right, but objects can also have infinite degree. To identify the root without selecting a side, note that it alone has infinitely many neighbors of degree at least ten. Every object has only one such neighbor, its root, because its other neighbors are position or auxiliary vertices. Hence every isomorphism preserves the root role, and the block recovery argument applies. The preceding countable-order reduction supplies hardness. For the upper bound existentially specify a bijection between the two computably testable list domains preserving and reflecting intersection. With supplied minimum length, literal integer products can also be verified by finite search: for a nonzero factor coordinate choose nonzero coordinates in the other two factors. Their absolute product is at least one, hence that factor coordinate is bounded by the maximum absolute array entry.
\paragraph{Limits of the conclusion.}
These are symmetries of a metric space and of the incidence system of products and shortest sums. A permutation preserving shortest sums of one tensor need not preserve other sums, scalar multiplication or tensor operations. There is no claim of a lift to ambient linear transformations. The tensor of this section and that of Theorem~\ref{thm:orbits} have different guarantees. Here exact isometries suffice; there the weaker distance comparison also provides uniform local simplicity.

\section{Exact integral symmetry and uniform local comparison on one tensor}
The exact-intersection construction and the normalized comparison of Theorem~\ref{thm:orbits} can in fact be combined. The additional ingredient is a separating template whose coefficient multipliers are signed units in every characteristic.

\begin{theorem}\label{thm:same-tensor}
There is one fixed integral three-way tensor of known rank with a supplied shortest integral list, and a positive integer \(K\), with the following simultaneous properties.
\begin{enumerate}
\item Over \(\mathbb Z\), its literal nonempty-intersection graph, its replacement-isometry group and the induced permutations of its rank-one products have all the conclusions of Theorems~\ref{thm:exact-intersection}--\ref{thm:exact-orbits}, with \(242\) replaced by \(2K\). In particular the orbit questions are \(\Sigma^1_1\)-complete, even on distinct lists sharing one prescribed set of \(2K\) products. The graph has diameter three and the exact metric has three positive distances.
\item For every normalized replacement cutoff in \([3/5,4/5]\), this integral comparison graph is unchanged. Over every infinite local ring the corresponding normalized graph is vertex-transitive and has the common decidable first-order theory of Theorem~\ref{thm:orbits}; over every finite nonzero local ring it has diameter two and the same quantifier-rank stabilization bound.
\item The normalized comparison at cutoff \(2/3\) is unchanged under simultaneous multiplicative errors of up to eight percent in the distance readings, over the integers and all the stated local rings.
\end{enumerate}
The normalized local graph is not asserted to equal the local literal nonempty-intersection graph or to determine its exact isometries.
\end{theorem}
\begin{proof}
\emph{A signed-unit separating template.}
Use the ten-square seed basis \(B_1,\ldots,B_{100}\) of Section 8 and the fresh bases \(U,V\) of the exact-intersection template, with columns ordered by increasing binary code (the first admissible centers are \(1,4\)). Write \(J=\mathbf1_{10}\mathbf1_{10}^{\top}\). Retain the matrix \(R\) of that template, but replace its second matrix by
\[
 S=\left[U^{-1}\left(\sum_{k=1}^{100}B_k\right)V^{-\top}+J-R\right]^\top.
\]
All entries are integers. The included finite certificate checks \(\det U=\det V=1\), that every column and pairwise difference of columns of each of \(R,S\) with an appended ones column has gcd one, and the identity
\[
 U(R+S^\top-J)V^\top=\sum_{k=1}^{100}B_k.
\]
For reproducibility, the maximum absolute entry of \(S\) is \(30026730278729710486097354\); the checks use only exact integral or rational arithmetic.

For a primitive old product \(uv^\top\), permit fresh ten-dimensional row and column spaces \(E,F\) with additional split blocks \(E\otimes F,\langle u\rangle\otimes F,E\otimes\langle v\rangle\), and extend the particular matrix by zeros. Here and below each factor misses at least one anchor position on its respective side, because its anchor restriction is zero or a scalar multiple of an old binary restriction. Thus each fresh column has a fixed zero at a missed anchor row, and each fresh row has a fixed zero at a missed anchor column. Minors against an anchor entry one force the entire fresh column and row to vanish at every rank-one point, over arbitrary rings. Conversely zero extension preserves every old point. Distinct templates use disjoint fresh coordinates and their mutual cross blocks are fixed to zero.

Use the pure seed basis in \(E\otimes F\), write \(p_i,q_j\) for the columns of \(U,V\), put \(P_j=UR_{\cdot j},Q_i=VS_{\cdot i}\), and set \(p=\sum_i p_i,q=\sum_j q_j\). Add the twenty products \((u+P_j)q_j^\top,p_i(v+Q_i)^\top\), and replace the old product by \((u+p)(v+q)^\top\). Reading the old block first and then the mixed blocks gives the integral basis property. If the old coefficient is \(s\), the tilted term has coefficient \(s\), the twenty mixed terms have coefficient \(-s\), and the square residual is \(sU(R+S^\top-J)V^\top\). The displayed identity therefore makes every square coefficient \(s\). All \(121\) descendant coefficients are exactly \(\pm s\), over every ring.

The primitive column and difference checks ensure separation of all mixed lines in each block over every field: the old factor is primitive and the new parts are nonzero and distinct modulo every prime after the proportionality scalar is fixed by the old part. The pure lines are separated by the seed and fresh-basis checks. Different blocks have nonzero disjoint new supports, and no new line coincides with an unexpanded old line. All factors are primitive and the anchor restrictions remain scalar multiples of old restrictions or zero. Thus the integral recovery and scheme theorem applies again, including after successive replacements and arbitrary base change.

\emph{Selective amplification.}
Begin with the intermediate coefficient basis of Theorem~\ref{thm:exact-intersection}, after the large-gap tag and simultaneous mixing but before the final separating templates. Let \(M\) be its number of directions. Its two label coefficients are the endpoint labels (up to translation); all \(M-2\) other coefficients are injective on the entire integral source. Apply the signed-unit template to every product. On the descendants of just the two label products, repeat the replacement for \(L\) generations in total, each time with independent fresh coordinates and zero mutual cross blocks. The preceding basis and scheme arguments apply inductively, since all anchor restrictions still miss a position and every new line has nonzero fresh support. Each coefficient is replaced by \(121\) signed copies. Thus there are \(K=121^L\) coefficients per label, and \(B_0=121(M-2)\) other coefficients. Take \(L\) so that \(K\ge 10(B_0+1)\). In particular this selective amplification does not require growing the nonlabel families. The private construction now gives
\[
 r=4K+2B_0+1.
\]
All original source points and the symmetric decoder are unchanged (new matrix coordinates are zero), the supplied origin still certifies the rank, and the unused witness remains free.

\emph{Exact incidence and the normalized local rule.}
The private markers distinguish the terms of different labels, and a unit coordinate of each primitive product gives exact cancellation over local rings. Distinct shortest lists have distinct common terms by injectivity of the source correspondence. Since the \(B_0\) other coefficients are injective over \(\mathbb Z\), two different integral lists over edges \(e,f\) have exactly \(2K|e\cap f|\) shared products; each endpoint owns its disjoint family of \(2K\) products, and every list has \(r-4K\) private products. All the exact graph, metric and incidence permutation arguments of Theorems~\ref{thm:exact-symmetries} and \ref{thm:exact-orbits} therefore apply, with this multiplicity and with the same two-hub graph as source. In particular every edge has infinitely many lists, and the computable marked hub representatives share precisely the fixed hub products.

Over any nonzero local ring, let \(j\) be the number of agreeing endpoints of distinct lists, and let \(b\) count the agreeing other final coefficients. The signed-unit property detects equality exactly even with zero divisors. Hence
\[
 |X\cap Y|=2Kj+2b,\qquad 0\le b\le B_0.
\]
Put \(a=2K,c=2B_0+1\). The replacement distance obeys
\[
 a(2-j)+1\le d(X,Y)\le a(2-j)+c,\qquad c<a/10.
\]
The integral two-hub source has disjoint edge pairs, and over every nonzero local ring all endpoint pairs lift as before. Consequently the diameter \(D\) satisfies \(2a+1\le D\le2a+c\). In either case the two estimates
\[
 j\ge1\ \Longrightarrow\ d/D<11/20,\qquad
 j=0\ \Longrightarrow\ d/D>20/21
\]
give exactly the desired graph for every cutoff in \([3/5,4/5]\). Over a local ring the unused witness gives at least as many representatives of each pair as ring elements; hence the complete rectangular label model, transitivity and equality-pattern decision proof of Theorem~\ref{thm:orbits} carry over. The eight-percent conclusion at cutoff \(2/3\) follows from
\[
 (11/20)(27/23)<2/3<(20/21)(23/27),
\]
using the same multiplicative bounds on the new supremum diameter. This comparison changes readings on a fixed domain, not the tensor entries or its shortest-list set.
\end{proof}

\section{Consequences and scope}
\paragraph{Exact multiplicities and topology.}
For \(X=\{s:\prod_{j=1}^{k}(s-j)=0\}\), the constructed tensor has exactly \(k\) unordered minimal decompositions over either \(\R\) or \(\C\), all rational. Its ordered space has \(r!k\) points. Taking \(s^2+t^2=1\) gives a circle of real decompositions; independent copies give products of circles. More generally arbitrary affine rational real algebraic sets occur with their topology, and arbitrary affine finite-type rational schemes occur with their algebraic structure.
\paragraph{Arithmetic and descent.}
For \(s^2=2\), the tensor has two real length-\(r\) decompositions and none of that length over \(\Q\). A point and its canonical list generate the same field by polynomial encoding and inverse. If an unordered list over a Galois extension \(K'/K\) is invariant, the symmetric decoder is fixed and belongs to \(X(K)\); the rational canonical encoding then shows that every summand is individually defined over \(K\). The converse follows directly.
\paragraph{Why the rank surplus matters.}
When the third unfolding has rank equal to tensor rank, minimal lists correspond to unordered bases of rank-one lines in its image. Two different such bases imply at least three: a new line from the second has at least two nonzero coordinates in the first, so either corresponding basis line can be replaced. Here the third unfolding has rank \(m+1\), from its independent private-row slices and the nonzero common block. Its difference from \(2m+1\) permits the two-point example.
\paragraph{Limitations.}
The theorem concerns a fixed tensor and exact decompositions at the certified length. If the source is empty in a field, the rank is strictly higher but not determined here. No assertion is made about nonminimal decompositions, projective or nonaffine source schemes, border rank, symmetric rank, or global stability with escaping lists.

\paragraph{Conclusion.}
The exact incidence identity determines the replacement metric and its symmetry action from whole summands alone. The signed-unit template permits that integral structure and the simpler normalized local graph to coexist in one tensor. Thus the arithmetic complexity, geometric realization and symmetry conclusions are consequences of a single controlled shortest-decomposition space, rather than separate choices of comparison data.

\section{Relation to prior work}
\subsection*{Rank, realization spaces and arithmetic universality}
Shitov~\cite{shitovrank} and Schaefer--\v{S}tefankovi\v{c}~\cite{SS} connect tensor rank to input polynomial feasibility. Their decision reductions and the restricted realization result do not by themselves identify every shortest unordered list above each input point. Shitov's nonnegative factorization universality theorem~\cite{shitovnmf} is a geometric precedent in a different model. Bernardi, Oneto and Santarsiero~\cite{loci} study the locus of rank-one terms that appear in minimal decompositions, rather than the entire space of lists.

Ganz~\cite{ganz1,ganz2,ganz3} studies scheme realization by linear sections of tensor orbit closures or border-rank cones and unique minimal spanning schemes in varying cubic families. Particularly close are Ganz's one-variable-entry integral rank construction~\cite{ganz5} and his universal computation in rank and subrank over subrings of the rationals~\cite{ganz4}. The former gives undecidable integral rank at the flattening threshold, recovery of prescribed computational witnesses, and noncomputable height bounds. The latter gives c.e.-complete equality tests on a tensor pencil (Corollary 13.3), and recovers prescribed output records from unrestricted equality witnesses (Theorems 14.1--14.2). Arithmetic universality and large witnesses are thus established precedents, also reflected in Shitov~\cite{shitovrank}; output recovery is not by itself a novelty claim here. The question here differs: the complete unordered shortest-list scheme is identified, rather than merely testing rank equality or recovering permitted records. The source may have nonreduced structure and the identification is integral under arbitrary base change. In Theorems~\ref{thm:undecidable} and~\ref{thm:smooth} the rank is already known and a shortest list is explicitly supplied; the undecidable predicate concerns a second shortest integral list. Theorem~\ref{thm:growth} studies worst-case lengths of second certificates even when the real family is trivial and modular second lists always exist. Theorem~\ref{thm:fixed} specifically constrains literal entries of a distinguished summand of one fixed tensor of known rank and gives smooth geometric and unrestricted local lifting guarantees for the same coordinate map. 

Hirst and Lempp~\cite{HL} and related computability work establish high complexity of infinite graph problems; Theorem~\ref{thm:chains} transports the effective tree obstruction to a matching relation between decomposition lists, not a single finite tensor decision problem. The scheme theorem identifies the sum fiber itself, including nonreduced structure and all characteristics. Vannieuwenhoven~\cite{condition} studies first-order conditioning by means of Terracini's matrix; Theorem~\ref{thm:exponent} concerns nonlinear residual exponents at singular as well as regular fibers. The logic interpretation also has classical antecedents: Jones~\cite{Jones} gives universal Diophantine equations, Harrington and Nies~\cite{HN} study coding and true arithmetic in the inclusion order of enumerable sets, and Nies~\cite{Nies} interprets standard arithmetic without parameters in the weak truth-table degrees. Theorem~\ref{thm:logic} obtains arithmetic from incidence of enumerable sets within one tensor matching structure; its proof applies more generally to enumerable relations with effective universal rows. Theorem~\ref{thm:decidable} compares the same matching language across base rings. The matching relation is extra structure, not the bare decomposition set or its topology. 

Theorems~\ref{thm:overlap}--\ref{thm:unmarked} remove entry selectors from the language via an unmarked overlap graph. Theorems~\ref{thm:orbits}--\ref{thm:groups} then encode classical countable graph isomorphism and symmetry in point orbits and stabilizers for one tensor under a fixed normalized replacement-distance rule. The orbit reduction uses a countable-order construction; the tensor-specific assertion is the realization of its instances in one bounded-diameter graph, not a new general graph-isomorphism theorem. Theorems~\ref{thm:exact-intersection}--\ref{thm:exact-orbits} replace the threshold by literal nonempty intersections and exact metric isometries, and identify the permutation action on the individual rank-one arrays. Theorem~\ref{thm:same-tensor} simultaneously realizes this integral structure and the simpler normalized comparison over local rings. Ganz~\cite{ganz6} also studies highly complex orbit relations for abstract symmetries of convex face orders, a different geometric object and real-game quantifier. The claims here concern the actual minimal decomposition lists and their discrete replacement metric; neither exact local isometry transitivity nor ambient linear symmetry is asserted. Our contribution concerns these exact representations and cross-base contrasts, not the invention of classical arithmetic interpretations or universality of computation. Pineda Montoya~\cite{PM} studies tensor restrictions with returned auxiliaries, a different witness model. Alter~\cite{Alter} studies tensor approximation and explicit output complexity; there is no approximation tolerance in the matching language. These comparisons specify mathematical distinctions and do not assert exhaustive bibliographic priority.

\subsection*{Computable structures, isometries and effective classification}
There is an extensive body of work in which graphs encode the complexity of classification of other countable structures. Friedman and Stanley~\cite{FS} organize Borel reducibility among isomorphism relations on classes of countable structures; their framework concerns real-coded presentations and Borel reductions, rather than the effective index-set statement here. Calvert~\cite[Theorem 2.1, expanded preprint]{calvert} establishes \(\Sigma^1_1\)-completeness for isomorphism of computable undirected graphs. Hirschfeldt, Khoussainov, Shore and Slinko~\cite{HKSS} transfer computability-theoretic properties by effective graph-to-algebra codings. The high complexity of the source isomorphism problem, and the use of graph coding to transport it, are therefore not new claims.

Automorphism orbits themselves are a standard subject of Scott analysis: Montalb\'an~\cite{Montalban} relates orbit definability and the complexity of Scott sentences. Gao and Kechris~\cite{GK} establish universal orbit-equivalence complexity for isometry of Polish metric spaces, in the Borel classification setting. Our countable replacement spaces with finitely many positive distances are discrete metric spaces. The assertion is not a new universality theorem for unrestricted Polish metric spaces, nor a claim that all such spaces arise as shortest-list spaces. Instead Theorems~\ref{thm:exact-intersection}--\ref{thm:same-tensor} identify the exact intrinsic distance and whole-product support structure in an explicit finite integer tensor, including fixed-object orbit questions on finite input lists. This permits direct arithmetic reductions without an externally supplied graph or arbitrary metric presentation. The same tensor also permits the contrasting normalized local-ring graph description.

The reconstruction of endpoints from common neighborhoods is a line-graph reconstruction of the kind classically associated with Whitney~\cite{Whitney}; we use an explicit minimum-degree bipartite argument, including infinite graphs and countably repeated edge classes. The continuous split maps specify which auxiliary symmetries survive in the actual product supports. They are not assertions that every abstract graph symmetry is realized by an ambient linear automorphism. This separation of the classical computability and graph-theoretic ingredients from the tensor-specific realization is the relevant novelty boundary. None of these comparisons establishes exhaustive priority.

\paragraph{Verification scope.}
The field-level exceptional-coefficient exclusion in Lemma~\ref{lem:rank} and the private-slice independence and rank-one-line recovery in Section 4, with supporting finite algebraic lemmas, have been checked in Lean over arbitrary fields. The preliminary pivot selection, complete scheme theorem, integral basis construction and arithmetic undecidability, output-growth, fixed-tensor relation, infinite-chain, logic, overlap, orbit, exact-isometry, simultaneous local-comparison and symmetry-group theorems, family and local-exponent theorems are not thereby formally verified. The integral determinant, finite enlargement data and both ten-dimensional coefficient templates have separately been checked by exact integer arithmetic using the supplied reader certificate. The separately supplied Lean files specify the exact checked hypotheses and conclusions.

\end{document}